\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}

\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,margin=1.09in,top=1.12in,bottom=1.07in,headheight=14pt]{geometry}
\usepackage{placeins}
\definecolor{sea}{HTML}{134B5E}
\definecolor{copper}{HTML}{913F21}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mathsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mathopsizes#1#2{\pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mathsizes{parenleft}{0028}\mathsizes{parenright}{0029}
\mathsizes{bracketleft}{005B}\mathsizes{bracketright}{005D}
\mathsizes{braceleft}{007B}\mathsizes{braceright}{007D}
\mathsizes{angbracketleft}{27E8}\mathsizes{angbracketright}{27E9}
\mathsizes{floorleft}{230A}\mathsizes{floorright}{230B}
\mathsizes{ceilingleft}{2308}\mathsizes{ceilingright}{2309}
\mathsizes{radical}{221A}\mathsizes{slash}{002F}
\mathopsizes{integral}{222B}\mathopsizes{summation}{2211}
\mathopsizes{product}{220F}\mathopsizes{union}{22C3}
\mathopsizes{logicaland}{22C0}\mathopsizes{circlemultiply}{2A02}
\pdfglyphtounicode{vextendsingle}{007C}\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{tildewide}{007E}\pdfglyphtounicode{tildewider}{007E}
\endgroup
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\makeatletter
\def\section{\@startsection{section}{1}\z@
  {1.25\linespacing\@plus.4\linespacing}{.52\linespacing}%
  {\normalfont\large\bfseries\color{sea}\raggedright}}
\def\subsection{\@startsection{subsection}{2}\z@
  {.85\linespacing\@plus.25\linespacing}{.26\linespacing}%
  {\normalfont\bfseries\raggedright}}
\def\subsubsection{\@startsection{subsubsection}{3}\z@
  {.54\linespacing\@plus.3\linespacing}{-.5em}%
  {\normalfont\itshape}}
\makeatother

\allowdisplaybreaks[1]
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf1}
\newcommand{\KL}{D_{\rm KL}}

\newcommand{\ent}{\mathsf H}

\newcommand{\mi}{\mathsf I}

\newcommand{\dd}{\,\mathrm d}

\definecolor{deep}{HTML}{184661}
\definecolor{rust}{HTML}{AB431F}
\definecolor{pine}{HTML}{126A61}
\definecolor{fog}{HTML}{EDF3F5}
\newcommand{\panel}[1]{{\color{deep}\sffamily\bfseries #1}}
\newcommand{\Q}{\mathsf Q}
\newcommand{\law}{\mathsf P}
\newcommand{\cats}{\operatorname{Cat}}
\newcommand{\HH}{\widehat{\ent}}
\newcommand{\II}{\widehat{\mi}}
\newcommand{\evid}{\mathcal E}

\newcommand{\Palt}{\mathsf P}
\newcommand{\cB}{\mathcal B}

\hypersetup{pdftitle={Predicting splits on a line from a folded tree},pdfauthor={Adam Guetz}}
\title[Predicting splits from a folded tree]{Predicting splits on a line from a folded tree}
\author{Adam Guetz}
\thanks{Learned Response Labs.}
\date{December 19, 2026}
\begin{document}

\begin{abstract}
Two observers watch a line of labels separate as the slope of a
Luce ranking increases. One sees the line. The other sees its
two halves folded together. Both keep only the first split of
each interval. Can they tell whether they saw the same clocks?
For groups of two layers, we give a test based on 66 comparisons
in the folded tree, each predicting two comparisons on the line.
At every population of at least $4{,}757$ labels, the chance of
a false alarm is below $4.55\%$ conditional on the fold. The
chance of a miss, averaged over the shared clocks, is below
$4.59\%$. We obtain these bounds by counting how many local
answers would have to change to reverse the decision.
\end{abstract}
\maketitle

Suppose group 10 opens before group 11 on the fold. Predict that
10 also opens first on the left arm of the line and on the right.
Group 10 is farther from the center on both arms. The prediction
therefore points left in one comparison and right in the other.
A preference for one physical direction helps one guess and hurts
the other.

\begin{figure}[h]
\centering
\begin{tikzpicture}[x=1cm,y=.8cm,font=\small]
\foreach \x/\label in {0/Left,7/Right}{
 \node[anchor=west] at (\x,3.93) {\panel{\label\ arm in physical order}};
 \draw[deep!40,thick] (\x+.04,3.15)--(\x+5.71,3.15);}
\foreach \x/\v/\c in {1/10/pine,2.3/11/rust,10.38/11/rust,11.68/10/pine}{
 \fill[\c!10,rounded corners] (\x-.56,2.68) rectangle (\x+.56,3.62);
 \node[\c] at (\x,3.15){$\v$};}
\foreach \x/\txt in {4.16/{to center},8.54/{to center}}{
 \node[fill=white,inner sep=2.6pt,text=deep!90] at (\x,3.15){\txt};}
\foreach \x/\y/\col in {1/5.02/pine,11.68/5.02/pine,2.3/7.66/rust,10.38/7.66/rust}
 \draw[thick,\col!70,-{Stealth[length=4pt]}] (\y,1.35)--(\x,2.61);
\foreach \x/\v/\c in {5.02/10/pine,7.66/11/rust}{
 \fill[\c!10,rounded corners] (\x-.75,.34) rectangle (\x+.75,1.27);
 \node[\c] at (\x,.8){$\v$};}
\node at (6.34,.8){$\prec$};
\node[anchor=east] at (4.0,.8){\panel{Fold}};
\node[anchor=west] at (8.73,.8){two predictions};
\end{tikzpicture}
\caption{The same prediction in two directions. Follow the green
arrows for group 10. A hit on one arm earns one point, whatever
happens on the other arm. Each box stands for two layers.}
\label{pairs:picture}
\end{figure}

Compare $10$ with $11$, then $28$ with $29$, and so on through
$1180$ with $1181$. Count both hits when both guesses are right.
\textbf{Reject independence at 77 or more hits out of 132.}
Choose the rule before seeing the trees. Increasing the sample
size changes the trees, but leaves these indices fixed.

\medskip
\noindent\textbf{How to read the result.} Section~\ref{sec-1} specifies
the data and gives the test. Sections~\ref{sec-3}--\ref{sec-offset}
derive its two error bounds. The appendices compare different
ways of protecting a comparison and ask what becomes possible
with much longer records.
\clearpage

\section{Two predictions per pair of groups}\label{sec-1}

\subsection{The two observations}\label{pairs-s1}

Take independent unit exponentials $E_1,\ldots,E_n$. Hold
$y_i=\log E_i$ fixed while increasing the slope $d$ from zero.
Rank $y_i+i d$ from smallest to largest, giving the smaller
label precedence at a tie. At each $d$ this is a Luce ranking
with rates $e^{-i d}$. A gap $j$ is \emph{clean} when all
labels through $j$ precede all later labels. The signed threshold
$b_j$ and the observed opening $B_j$ are
\begin{equation}\label{pairs:open}
 b_j=\max_{a\le j<c}\frac{y_a-y_c}{c-a},\qquad B_j=\max(0,b_j).
\end{equation}
Write $D_j=\max(B_j,B_{n-j})$ for the opening on the fold.
For example, if the times on one arm of a group are $1,6$
and on the other are $5,2$ in matching layer order, the fold
opens at $5$. The two arm minima, $1$ and $2$, belong to
different layers.

A layer pairs gap $j$ with gap $n-j$. Keep $q=\lfloor(n-1)/4\rfloor$
groups of two layers each, beginning at the outside. For group
$i$ take $j\in\{2i-1,2i\}$ and form
\[
 L_i=\min_j B_j,\quad W_i=\min_j B_{n-j},\quad
 Z_i=\min_j D_j.
\]
Thus both gaps must be clean in the \emph{same} layer to open the
fold. The two observations are the minimum Cartesian trees $T,U$
of the respective lists
\[
             A=(L_1,\ldots,L_q,W_q,\ldots,W_1),
                 \qquad C=(Z_1,\ldots,Z_q).
\]
The root is the position of the earliest entry. Repeat on each
side, preserving the list as inorder. Break ties by the earlier
position \emph{in that list}, including on the physical right.
Any priorities respecting ancestry recover the earliest entry in
every interval. In particular, every adjacent comparison is known.

Under $\Palt$ the observers use the same clocks. Under $\Q$ the
two trees are independent with their actual marginal laws. In
particular the ordinary observer uses one complete line. Shared
clocks allow every pair of tree shapes at this width
\cite[Theorem~4.1]{grouping}. Detection must rely on frequencies.

\subsection{A test from two trees}
At each chosen pair of adjacent groups, ask which group wins
on the fold. Give one point on each arm where the same group
wins. Write $H$ for the total. Each comparison uses the
\emph{full} tree, including when more labels are available.

\begin{theorem}[Separated comparisons]\label{offset:main}
Fix 66 integer indices $i_1<\dots<i_{66}$ in advance. Suppose
\[
 i_1\ge10,\qquad i_{b+1}-i_b\ge18,\qquad n\ge 4i_{66}+37 .
\]
At width two ask the fold to predict the earlier of $i_b,i_b+1$ on
each arm, using both full trees. For the
total $H$ of the 132 hits,
\[
 \Q(H\ge77\mid U)<0.0454645,\qquad
 \Palt(H<77)<0.0458577 .
\]
The first bound holds for every admissible folded tree and also
with the folded times given. The second averages over shared clocks.
In particular $i_b=10+18(b-1)$ works for every $n\ge4{,}757$.
\end{theorem}

The first bound lets the folded observer fix the predictions
and ask for a false alarm guarantee for that particular record.
The second does not promise the same power on every folded tree.
For the stated spacing $4\cdot1180+37=4757$ is sufficient.
Determining the least possible population remains open.

\subsubsection*{Using the rule}
For $n\ge4{,}757$ take $i=10,28,\ldots,1180$
(Theorem~\ref{offset:main}). Fix the indices before observing the trees. In each tree number the nodes in the given inorder,
starting at 1. Assign distinct priorities by visiting parents
before children. Call the resulting vectors $a,z$ in list order.
For each chosen $i$, form the three bits
\[
  \ind_{\{z_i<z_{i+1}\}},\qquad
  \ind_{\{a_i<a_{i+1}\}},\qquad
  \ind_{\{a_{2q+1-i}<a_{2q-i}\}} .
\]
For each of the last two, add one if it agrees with the first.

For instance, 33 pairs scoring twice and 11 scoring once, with
zeros on the others, just reach 77. A traversal giving each
node its depth works as well. Adjacent nodes are comparable
by ancestry, even though other pairs at equal depths need not
be. This uses linear work and storage in $q$. At the smallest
population $q=1189$ and the two input lengths are $2378$ and
$1189$. The test needs no split times or rankings.

\subsection{Where the evidence comes from}
The same exponential draws have two possible roles. A draw
can help a group win a comparison on one arm, and it can
complete the pair of openings that wins on the fold. Under
sharing the two ordinary answers will often agree with the fold
together. Under independence a bias to the left in physical
order cancels when we add the two hit probabilities. Neither
argument gives 132 independent fair coin tosses.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}clp{8.1cm}@{}}
\toprule
 & Quantity & Role in the proof\\
\midrule
\S\ref{sec-3} & One pair & Compute the advantage from four sites
on each of two independent infinite arms.\\
\S\ref{sec-4} & The sum & Compare the two score tails over
independent copies, allowing adverse changes to local hits.\\
\S\ref{sec-offset} & The margin & Couple these copies to disjoint
pieces of the line. Charge a disturbance only if enough hits
can change to cross the cutoff.\\
\bottomrule
\end{tabular}
\end{center}

The location of the probes matters. In \cite{cuts} each observed
gap in a sparse layout contains many possible sites for its
first cut. Here every group uses just two layers and runs
from a fixed end of the line. We can read the comparison of
two adjacent groups wherever it occurs in the tree. The error
bounds below use the finite clock law, without a limit in the
number of probes or an independent exponential approximation
for the gaps.

\FloatBarrier
\section{Four sites and a stationary calculation}\label{sec-3}

We isolate the effect of sharing before estimating interference
from exterior labels. Take two independent doubly infinite
sequences of log clocks in physical order. Read the second in
reverse to align the layers. Write $s$ for the running slope in
the integrals below, reserving $d$ locally for distances.

Equation~\eqref{pairs:open} makes sense on each bilateral arm.
At any positive slope the expected number of inverted pairs
across a given gap is at most $\sum_{d\ge1} d e^{-ds}<\infty$.
At zero, infinitely many disjoint pairs give an inversion almost
surely. Thus the maximum is attained and positive. Distinct
edges have distinct positive slopes almost surely by continuity.
An edge attaining the opening time at two different gaps would
force an intermediate height to equal both endpoint heights at the
crossing, another null event. This also proves distinctness of
positive times in the finite experiment.

\subsection{The first two cuts among four}\label{block-s6}\label{block:arm}

Each trial compares two groups on each arm. Use $k$ layers per
group, with $k=2$ in Theorem~\ref{offset:main}. We include the
case $k=1$ for comparison in Appendix~\ref{sec-2}. The two groups
occupy $2k$ consecutive
sites on each arm. Let $D_0\in\{0,1,2\}$ count how many
ordinary predictions from the fold are correct. Put
\[
 a_*=\PP\{\text{arms pick the same group}\},\qquad
 b_*=\PP\{D_0=2\}.
\]
Here both arms are compared in layer order. If they
disagree, exactly one is correct. Thus
\begin{equation}\label{block:raw}
 \E D_0=1+2b_*-a_*,\qquad
 \E z^{1-D_0}=1+(z-1)a_*-(z-1/z)b_*
 \quad(z\ge1).
\end{equation}

\subsubsection*{A sufficient order event}
At width one, $a_*=b_*=2c(1-c)$, where $c$ is the
probability that the first physical site beats the second.
At width two write $\alpha_i$ for the probability that site
$i$ is first among four consecutive sites, numbered in
physical order. Write $\tau_i$ for the probability that $i$
is first and the other site of its half is second. The
four directed events in order are $12,21,34,43$. Let
$\sigma$ exchange positions 1 and 3, and 2 and 4.
\begin{lemma}\label{block:pair}
With $c=\alpha_1+\alpha_2$ at width two,
\begin{align}
 a_*&=2c(1-c),\nonumber\\
 b_*&\ge 2(\alpha_1\alpha_4+\alpha_2\alpha_3)
    +2\left(\sum_{i=1}^4\tau_i\alpha_{\sigma(i)}
              -\tau_1\tau_3-\tau_2\tau_4\right).\label{block:two}
\end{align}
\end{lemma}
\begin{proof}
Reflect the second arm. Matching earliest layers give the
first term. Now suppose the first two arrivals on the
first arm are $1,2$ and the other arm starts at layer 2,
that is, its physical site 3. On each arm the arrival at
layer 2 beats both sites of the other half. Hence its
pair is completed before either pair of that half.
This works for each of the four initial pairs and also
with the roles reversed. These events use distinct
earliest layers. Intersections between the two choices
of arm occur exactly when both specified initial pairs
are present, with opposite first layers in the same half.
Subtract their probabilities once. Independence gives
\eqref{block:two}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.91cm,y=.81cm,font=\small]
\foreach \x/\a/\b/\c/\d/\e/\f/\g/\h/\lab in
{0/1/4/5/7/8/2/3/6/{Two early neighbors},
 6.95/1/8/5/7/6/2/3/4/{A reversal}}{
 \node at (\x+2.75,3.45) {\panel{\lab}};
 \fill[deep!7,rounded corners] (\x+1.03,0) rectangle (\x+2.94,2.94);
 \fill[fog,rounded corners] (\x+3.03,0) rectangle (\x+4.94,2.94);
 \foreach \y/\p in {2.41/Left,1.55/Right,.48/Later}
   \node[anchor=east] at (\x+1,\y) {\p};
 \foreach \j/\u/\v in {1/\a/\e,2/\b/\f,3/\c/\g,4/\d/\h}{
   \draw[deep!28,very thick] (\x+\j+.5,2.41)--(\x+\j+.5,1.55);
   \foreach \y/\n in {2.41/\u,1.55/\v}
    \node[circle,draw=deep,fill=white,minimum size=4.95mm,inner sep=1pt]
     at (\x+\j+.5,\y) {\n};
   \node at (\x+\j+.5,.48){\pgfmathparse{int(max(\u,\v))}\pgfmathresult};
 }
 \draw[pine,line width=1.1pt] (\x+1.5,2.41) circle[radius=3.35mm];
 \draw[pine,line width=1.1pt] (\x+2.5,1.55) circle[radius=3.35mm];
}
\foreach \x in {2.5,10.45}
 \draw[rust,line width=1.4pt] (\x-.21,.2)--(\x+.21,.2);
\end{tikzpicture}
\caption{Each panel gives one possible joint order. Both rows
read in layer order. The leftmost two sites form one group.
Both ordinary answers favor that group in each panel. On the
left the second site beats sites 3 and 4 on each arm. On the
right the third pair completes first.}\label{block:pairs}
\end{figure}

\subsubsection*{Numerical targets}
All the following entries are lower bounds with common
denominator $10^8$. The last row uses just two consecutive
sites. Sections~\ref{block:flux} and \ref{block:integration} give the
derivation.
\begin{equation}\label{block:bounds}
\begin{array}{c|rrrr}
 &1&2&3&4\\ \hline
 \alpha_i&32301423&23614516&21146406&21756210\\
 \tau_i&17849842&6947248&9237637&7539833\\
 \text{first of two}&57290039&42510491&&
\end{array}
\end{equation}
Write $l_i,t_i$ for the first two rows after division.
For the first term of \eqref{block:two} use
\[
 2\left(l_1l_4+l_2l_3+
                (1-\textstyle\sum_i l_i)\min_i l_i\right)
\]
by expanding in the nonnegative remainders. For the
second term decrease each $\tau_i$ to $t_i$ first. Its
partial derivative is $2(\alpha_{\sigma(i)}
-\tau_{\sigma(i)})\ge0$. Now decrease the $\alpha_i$
to $l_i$. The two terms give together $b_*\ge0.40297493$.
Using $c\ge l_1+l_2>1/2$ gives an upper bound for $a_*$.
At width one use the last row of \eqref{block:bounds} directly.
In summary
\begin{equation}\label{block:excess}
 \E D_0-1\ge
 \begin{cases}
  0.48878145 & (k=1),\\
  0.31294953 & (k=2).
 \end{cases}
\end{equation}
We will use the unrounded formulas for the exponential
moment. No assumption on the relative speeds of the two
races is needed for the order event itself.

\subsection{Counting the instant a gap opens}\label{block-s7}\label{block:flux}

\subsubsection*{A crossing identity}
On one bilateral physical arm number the gap of interest
zero. At slope $s>0$ put
\[
 x=e^{-s},\qquad
 T_i=E_i e^{is},\qquad
 \lambda=\sum_{j\ge1}x^j=\frac{x}{1-x},\qquad
 \eta=\frac1{1-x}.
\]
Here $i$ is a label. The tilted clocks are independent
exponentials with rates $x^i$. Let $M$ now denote the
last time on the left, at label $-d$, and $J$ the first
label on the right in arrival order. Let $C_0$ be the
event that gap zero is clean and set $p=\PP(C_0)$.
The left maximum is finite and attained by summable tails.
On $C_0$, conditionally on the left, the right clocks
minus $M$ are fresh exponentials. In particular $J$ then
has probabilities $(1-x)x^{j-1}$, $j\ge1$, with mean
$\eta$. All questions about clean gaps strictly to
the left now concern only the left order. Similarly
the right order alone decides those strictly to the right.

\begin{lemma}[Crossing measure]\label{block:fluxlem}
Specify a pattern of clean and dirty gaps at finitely
many other positions. Let $F$ denote its indicator at
slope $s$. The probability that gap zero first opens
in $\dd s$ with that pattern has density
\begin{equation}\label{block:cross}
       \E\big[\ind_{C_0} F\,\lambda M(d+J)\big].
\end{equation}
In particular the unrestricted density is $\dot p$,
the derivative with respect to $s$.
\end{lemma}
\begin{proof}
Fix the winning endpoints $-d,j$. At their crossing write
$u=E_{-d}e^{-ds}=E_j e^{js}$. Changing their original
exponentials to $(s,u)$ gives absolute Jacobian
$(d+j)u e^{(d-j)s}$. Take the density of the left
maximum at $u$ with its label, which already accounts
for the factor $e^{ds}$ and the left endpoint density.
The right contributes survival $e^{-\lambda u}$
and the remaining endpoint factor $x^j$. The other
right clocks, shifted by $u$, are independent exponentials.
Thus the right order is that of a fresh race with first
index $j$. This is also the conditional order given $J=j$
on $C_0$, since the additional wait to the first arrival
there has no effect on the order. At the tie the left
index precedes the right one. On each side the prescribed
clean gaps therefore use exactly these orders. The weight
relative to $C_0$, with first index weight $x^j/\lambda$,
is $(d+j)u\lambda$. Sum over endpoints. Positivity and
finite attainment follow from the inversion bound at the start of this section. Simultaneous
different crossings have probability zero. This proves
the identity of measures, with the density understood
almost everywhere.
\end{proof}

\subsubsection*{Excluding other early arrivals}
For the residual right race let $u_h$ be the probability
that its first $h$ physical labels arrive before the rest.
The sum of rates is normalized to one. Write
\[
 r_i=(1-x)x^{i-1},\quad
 R_j=x^h+\sum_{a=j}^h r_{\pi_a},\qquad
 w(\pi)=\prod_{j=1}^h\frac{r_{\pi_j}}{R_j},\qquad
 \mu(\pi)=x^h\sum_{j=1}^h R_j^{-1}
\]
for a permutation $\pi$ of these $h$ labels.
The unused tail races at rate $x^h$. The conditional
mean time spent on the $h$ arrivals, measured in units of
the later total rate, is $\mu(\pi)$. Define five weights
\begin{equation}\label{block:weights}
 (u_h,m_h,d_h,f_h,v_h)=
 \sum_{\pi} w(\pi)
  \big(1,\mu(\pi),h-\pi_h,(h-\pi_h)\mu(\pi),\pi_1\big).
\end{equation}
In the flux calculation $h\le3$.

Given one clean gap, the probability of specified additional
clean gaps on the right is the product of the $u_h$ over
successive distances. This follows from residual independence
and geometric rates. The joint probability of clean gaps at
any specified increasing list is therefore $p$ times that
product. In particular the indicator process at this
\emph{single slope} is reversible by inclusion and exclusion.
The probability $G_l$ that none of the previous $l$ gaps
is clean given the clean gap equals the analogous probability
on the right, where the last additional clean gap gives
\begin{equation}\label{block:void}
 G_0=1,\qquad G_l=1-\sum_{h=1}^l u_hG_{l-h}.
\end{equation}
The reversal here does not extend to the order of arrivals
as $s$ changes, as \eqref{block:bounds} already shows.

Let $A_l,B_l$ be the expectations of $\lambda M$ and
$d\lambda M$, multiplied by the indicator of $C_0$
and of no clean gap in the preceding $l$ sites.
Let $V_r$ be the expected first right index times the
indicator of no clean gap in the next $r$ sites in the
fresh race. Write $A=A_0$. The recursions are
\begin{align}
 B_0&=\dot p-\eta A,\qquad V_0=\eta,\nonumber\\
 A_l&= A-\sum_{h=1}^l
      \left(x^h u_h A_{l-h}+m_h pG_{l-h}\right),\label{block:mom}\\
 B_l&= B_0-\sum_{h=1}^l
      \left(x^h d_h A_{l-h}+f_h pG_{l-h}\right),\nonumber\\
 V_r&=\eta-\sum_{h=1}^r v_hG_{r-h}.\nonumber
\end{align}
For the left subtractions choose the \emph{leftmost} clean
gap among the previous $l$, at distance $h$. The preceding
$l-h$ must be dirty. Between this chosen gap and zero
require all $h$ labels to finish before the rest, allowing
additional internal clean gaps. The earlier duration is
rescaled by $x^h$, and the next $h$ arrivals add mean
$\mu(\pi)$. The new last offset is $h-\pi_h$.
This gives both left formulas. For the right subtraction
choose the rightmost following clean gap. The first index
is $\pi_1$ and the last $r-h$ gaps must be dirty.

By \eqref{block:cross}, the density at site $l+1$ of being
the first among $l+1+r$ is
\begin{equation}\label{block:winner}
                  V_r A_l+G_r B_l .
\end{equation}
The factors for the left include $p$, those for the right
are under the fresh law. This distinction is needed for
the normalization.

\subsubsection*{One adjacent clean gap required}
To count the first two sites in order $ij$, integrate the
density of a crossing at $j$ with $i$ already clean and the
other two dirty. At a specified clean predecessor one
step away the added last offset is zero, $u_1=1-x$,
$m_1=x(1-x)$. A specified clean successor one step away
forces $J=1$. Hence the four integrands for
$\tau_1,\ldots,\tau_4$ are
\begin{equation}\label{block:directed}
\begin{array}{c|l}
12 & x(1-x)(A+p)V_2\\
21 & (1-x)G_2(A+B_0)\\
34 & x(A_2+pG_2)\\
43 & (1-x)(A_2+B_2).
\end{array}
\end{equation}
For example in order 34 the preceding two gaps before
site 3 must be dirty. The crossing at 4 uses the first
right index without constraints, of mean $\eta$.
This cancels $1-x$. In order 21 it is the two sites
after site 2 that must be dirty.

\subsection{An enclosure by positive integrals}\label{block-s8}\label{block:integration}

\subsubsection*{Endpoint products}
Put $w_j=(1-x)x^{-j-1}$ for $j\ge0$ and
\begin{equation}\label{block:products}
 P_b(x)=\int_0^\infty z^b e^{-z}
       \prod_{j\ge0}(1-e^{-w_j z})\dd z,\qquad b=0,1 .
\end{equation}
The product is the distribution function of $\lambda M$.
Integration by parts gives $p=P_0$, $A=P_1-P_0$.
Both $P_b$ decrease with $x$. We give details of the
certification of \eqref{block:bounds} so that no extrapolation
of a numerical derivative is needed.

Retain $H=12$ factors. Inclusion and exclusion integrates
them as signed terms
$(1+\sum_{j\in S}w_j)^{-1-b}$. At a rational endpoint
round each signed term down in units of $2^{-80}$ and
allow $2^{12}-1$ units upward. At least the empty term
is exact. Omitting factors increases the product. For
terms omitted from $J\ge H$ onward bound their total
loss by the least, over $0\le l\le H$, of
\begin{equation}\label{block:omit}
 \frac{(l+b)!\,\prod_{j<l}w_j}
      {w_J^{\,l+b+1}(1-x^{l+b+1})}.
\end{equation}
Indeed use $\sum_{j\ge J}e^{-w_j z}$ for the omitted
failure probability, keep $l$ initial factors bounded by
$w_j z$ and integrate, even dropping $e^{-z}$. For
$x>3/4$ also price $j=12,\ldots,18$ separately with
$e^{-z}$ and the first six factors retained, by the same
signed sum with $w_j$ added to each denominator before
exponentiation. Round up and add \eqref{block:omit} at $J=19$.
Use the smaller of the two error bounds.

\subsubsection*{Telescoping the large term}
Integrate only on
\[
              x_i=i/16384,\qquad 4\le i\le14336 .
\]
These are endpoints of 14,332 panels. The total densities
are nonnegative, so omitting both tails gives lower bounds.
The individual terms into which we split a density need
not be positive. Write each density times $\dd s$ as
\[
                     D(x)\dd p(s)+K(x)\dd s .
\]
For \eqref{block:winner} the multiplier $D$ is $G_r$.
Evaluate the remaining part as
\[
 (V_r-\eta G_r)A_l+G_r(B_l+\eta A_l-\dot p),
\]
where \eqref{block:mom} cancels $\dot p$ identically. For
\eqref{block:directed} in displayed order the multipliers are
$0,(1-x)G_2,0,1-x$. For the two-site winners they are
$G_1,1$, with remaining parts $xA,-x(A+p)$.

On the panel from $x_i$ to $x_{i+1}$ use the endpoint
enclosures for both decreasing integrals in \eqref{block:products}.
Enclose $K$ on the entire interval and multiply by
$\log(x_{i+1}/x_i)$. For $D$ take lower step values
$D_i$ by using $G_r(x_i)$ and $1-x_{i+1}$ wherever
applicable. Indeed $G_r$ increases with $x$ by coupling
the residual clocks, since decreasing the slope can
only remove clean gaps. With $p_i=P_0(x_i)$ and
$I=4$, $J=14336$, take a lower bound on
\begin{equation}\label{block:tel}
 \sum_{i=I}^{J-1}D_i(p_i-p_{i+1})
 =D_I p_I+\sum_{i=I+1}^{J-1}(D_i-D_{i-1})p_i-D_{J-1}p_J .
\end{equation}
The direction of the increment is reversed because $s$
decreases in $x$. For the four first positions the
increments of $D_i$ are nonnegative. For the directed
pairs we keep both signs by interval multiplication.
The calculations use 128-bit Arb balls after the
integer bounds. Rounding the resulting lower endpoints
down gives \eqref{block:bounds}.

The cancellation in \eqref{block:tel} occurs before interval
rounding. Subtracting separate enclosures charges for each
interior endpoint twice. Using its net multiplier leaves
only the difference of two adjacent weights. This matters
because the power bound depends on the small margin by
which $\E D_0$ exceeds one.

\FloatBarrier

\section{Comparing counts under independence and sharing}\label{sec-4}

For the moment suppose we have $t$ comparisons, each using
a pair of disjoint physical pieces with independent extensions.
Call one such pair a block. Under independence we seek an
upper bound on the number of hits. Under sharing we seek a
lower bound. Both comparisons allow a small set of changes to
the answers. Section~\ref{sec-offset} accounts for the remaining
dependence between blocks.

\subsection{Two comparisons for counts}\label{pairs-s2}\label{pairs:counts}

Start with pieces of the line containing the four central
gaps on their respective arms. Use disjoint pieces for all $2t$
arms. Keep the actual clocks inside each piece and extend
that piece by fresh independent clocks at all other
integer sites. Call this a \emph{virtual arm}. It has the stationary
law on the bilateral line. Always extend in physical order, then
reflect the right arm to pair the layers. The virtual pairs are
independent. Under $\Q$ extend the ordinary record alone after
fixing the fold. Under $\Palt$ form a virtual fold from each pair.

\subsubsection*{Under independence}
Suppose a virtual success is counted as usual except that
an unsafe comparison gets a point whatever its outcome. The
unsafe event is a function of the single physical arm, the
same function on both arms, with probability at most $e\in[0,1]$.
The virtual arms of a block are independent given the fold.
The success chances $u,v$ therefore satisfy
\[
                 u+v=1+\PP(\text{unsafe})\le1+e .
\]
Indeed, on the safe event the two requested physical directions
are complementary under the common arm law.

\begin{lemma}[Upper count]\label{pairs:upper}
Write a probability vector in order $0,1,2$ as the coefficients
of its generating polynomial. Put
\[
 A_e(z)=\big((1-e)/2+(1+e)z/2\big)^2,\qquad
 B_e(z)=z(1-e+ez).
\]
For any integer $h$, the chance of at least $h$ points over $t$
independent pairs is at most the largest upper tail among
$A_e^{t-j} B_e^j$, $0\le j\le t$.
\end{lemma}
\begin{proof}
Increase the two probabilities to sum to $1+e$ without exceeding
one. With that sum fixed the pair polynomial is affine in $uv$,
which ranges between $e$ and $(1+e)^2/4$. These endpoints give
$B_e,A_e$. The product of the mixtures is a mixture of products.
\end{proof}

\subsubsection*{Under sharing}
For the stationary count $D_0$ of Section~\ref{block:arm} we use
\begin{equation}\label{pairs:order}
                  a_*\le a=0.493001,\qquad b_*\ge b=0.402974.
\end{equation}
Indeed, by Section~\ref{block-s6} the first half wins on
a physical arm with probability $c\ge l_1+l_2=0.55915939$.
Thus $a_*=2c(1-c)<0.493001$, and the same four-site calculation
gives $b_*\ge0.40297493$. Rounding outwards leaves rational
bounds that suffice for both tails.

\begin{lemma}[Lower count]\label{pairs:lower}
Let $D$ be obtained from $D_0$ by deleting points with
$\E(D_0-D)\le L\le\min(b,1-a)$. Define
\[
 \begin{split}
 A^L&=(a-b,\ 1-a+L,\ b-L),\\
 B^L&=(a-b+L,\ 1-a-L,\ b).
 \end{split}
\]
For independent such $D$'s the chance that their sum is below $h$
is bounded by the largest lower tail at $h-1$ over products with
$t-j$ factors $A^L$ and $j$ factors $B^L$, $0\le j\le t$.
\end{lemma}
\begin{proof}
Let $p_i=\PP(D=i)$. A disagreement yields one hit, so the original
masses at zero and two are $a_*-b_*$ and $b_*$. Each lost point
increases the difference of the two masses by one in expectation.
Thus
\[
 p_0\le a-b+L,\qquad p_2\ge b-L,\qquad p_0-p_2\le a-2b+L.
\]
Choose $\theta$ between $\max(0,p_0-a+b)$ and
$\min(L,p_2-b+L)$. The law with masses $a-b+\theta$ at zero
and $b-L+\theta$ at two is stochastically below $D$ and lies
on the segment joining the displayed laws. Expand the product.
\end{proof}

The endpoints need not be ordered. At one trial, moving mass from
one to zero hurts the chance of reaching one, while moving mass
from two to one hurts the chance of reaching two. We check every
product count in both lemmas.

\subsection{Opening probabilities and a first bound}\label{pairs-s3}\label{pairs:opening}

Fix $s>0$ and use $x=e^{-s}$. Increasing the slope decreases $x$.
Let $p$ be the stationary probability that one gap is clean at $s$.
For the residual race on labels $1,2,\ldots$ let $u_h$ be the
probability that the first $h$ labels beat the tail, and $G_l$ the
chance that the first $l$ gaps are all dirty. Write $u_0=G_0=1$.
For $h\ge1$,
\begin{equation}\label{pairs:product}
 u_h=\int_0^\infty e^{-z}
       \prod_{j=1}^h(1-e^{-(1-x)x^{-j}z})\dd z,\qquad
                 p=\lim_{h\to\infty}u_h .
\end{equation}
Indeed the tilted exponentials $E_i e^{is}$ have rates $x^i$.
Scale by the rate of the minimum of the entire tail, then condition
on this minimum. Extending the left side gives the limit.

Given a clean gap, at the last arrival to its left the right clocks
are fresh exponentials. A further clean gap at distance $h$ thus
has probability $u_h$. Iterating gives the probability of any
specified set of clean gaps as $p$ times the product of the $u_h$
over successive spacings. For a residual race include also the
distance from the origin to the first specified gap.
Decomposing at the last clean gap gives
\[
 G_l=1-\sum_{h=1}^l u_hG_{l-h},\qquad
 F_l=\sum_{i=0}^{l-1}G_i,\qquad R_l=p F_l .
\]
Here $R_l$ is the probability of at least one clean gap among $l$
stationary gaps. Write $S$ for the later of the two central
group times on one virtual arm, and $C$ for its distribution
function at $s$. Inclusion and exclusion give
\begin{equation}\label{pairs:both}
               C=2R_2-R_4 .
\end{equation}
We write $R_l(x), C(x)$ when using the inverse ratio. They decrease
in $x$ by the common clock coupling. The $G_l$ increase in $x$.

\FloatBarrier
\section{How many changes can reverse the decision?}\label{sec-offset}
A crossing can change an answer without changing the decision.
If the score is three or more points from the other decision,
one or two altered answers cannot suffice. We use this margin to
shorten the spacing. Two facts make it possible. An intervening
label reduces a crossing from outside on both sides to a crossing
from one side. A pair of sufficiently separated disturbances
then has a product bound.

We now prove Theorem~\ref{offset:main}. Number the comparisons
$b=1,\ldots,66$. In this section $i$ denotes any of their
chosen indices $i_b$. An exterior edge has at least one
endpoint outside the piece under consideration.

\subsection{The two windows and the intervening label}
For index $i$ keep 36 consecutive labels starting at
$2i-14$ and $n-2i-15$, both in increasing physical order. Number
each piece from 0 through 35. The four gaps follow local labels
13 through 16 on both pieces, with reversed layer order on the
second. Consecutive starts along an arm differ by at least 36.
The first left start is at least 6, the outer right end is at
most $n$ and the distance between the inner pieces, from last
label to first, is $n-4i_{66}-36\ge1$. In particular all 132
pieces are disjoint.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.89cm,y=.81cm,font=\small]
\fill[deep!6,rounded corners] (1.12,.16) rectangle (10.52,2.82);
\fill[pine!15] (3.63,.19) rectangle (5.23,2.78);
\fill[rust!13] (5.23,.19) rectangle (6.83,2.78);
\foreach \x/\a in {1.35/0,3.23/13,4.43/14,5.23/15,6.03/16,7.23/17,10.25/35}{
 \fill[deep] (\x,.94) circle[radius=1.9pt];
 \node[below] at (\x,.88) {\a};}
\draw[deep] (1.35,.94)--(10.25,.94);
\foreach \x/\a in {3.63/1,4.43/2,5.23/3,6.03/4}{
 \draw[thick,rust] (\x+.40,.83)--(\x+.40,1.08);}
\draw[deep,very thick] (5.23,.94) circle[radius=4pt];
\node[pine] at (4.43,2.44) {first};
\node[rust] at (6.03,2.44) {second};
\draw[deep,thick,-{Stealth}] (.13,1.12) to[out=63,in=148] (5.16,1.14);
\draw[deep,thick,-{Stealth}] (5.32,1.14) to[out=32,in=112] (11.46,1.12);
\node at (.1,.74) {$i'$};
\node at (11.5,.74) {$j'$};
\node[deep] at (5.23,-.22) {intervening label};
\end{tikzpicture}
\caption{The two halves of a comparison in physical order. Label
15 lies after every possible first-half opening and before every
second-half opening. At one slope, if $i'$ ranks after $j'$ then
at least one of the two indicated comparisons is inverted.
Distances away from the four gaps are compressed.}\label{offset:pivot}
\end{figure}

Supply each piece with independent fresh exterior clocks as in
Section~\ref{pairs:counts}. An assertion about a virtual arm refers
to this extension. In this section set $x_0=13/16$, $s_0=-\log x_0$.
Write $C_s$ for the event that at slope $s$ both halves have opened
on a particular virtual arm. This means at least one clean gap
in each of the pairs $(13,14)$ and $(15,16)$. Its probability is
$C(x)$ of~\eqref{pairs:both} with $x=e^{-s}$. As before $S$ is the
later of the two half opening times, so $C_s=\{S\le s\}$.

Call an arm \emph{marked} if at some $s\ge s_0$ with $C_s$ a central
gap first opens on an edge having an exterior endpoint. Say the
mark is joint if at that same slope the partner also satisfies
$C_s$. The partner always means the other arm of this one comparison.
Under $\Q$ condition on the fold and give a point whenever $S\le s_0$
or the arm is marked. Otherwise use its virtual answer against the
given fold. Under $\Palt$ use the virtual pair and its own virtual
fold. Delete a hit if $S\le s_0$ on its arm, its arm is marked, or
the partner has a joint mark. The resulting block scores are
independent across the 66 comparisons under the relevant law.

\begin{lemma}[Contact]\label{offset:contact}
A gain over the upper comparison under $\Q$ or a loss from the
lower comparison under $\Palt$ requires an actual exterior edge of
slope $s\ge s_0$ through a gap clean on the touched virtual arm at $s$,
with $C_s$ on that arm. Two lost points in a block require contacts
on both arms or a contact with $C_s$ also on the partner.
\end{lemma}
\begin{proof}
Consider a point that changes adversely. Its scored arm has
$S>s_0$ and no mark. Each gap of its virtual losing half therefore
has an internal attaining edge, since at either opening $C_s$ holds.
The loser cannot advance. For an ordinary decision to change,
the first gap of the virtual winner must be delayed to at least $S$,
so its attaining edge must use an exterior endpoint. At that
edge's slope the winning gap was already clean on the virtual
arm and its losing half had opened. This gives the asserted contact.

For a retained match lost through a change of the fold, let $S_f$ be the
virtual folded loser's time. It is at least both ordinary losing times.
Every layer of this loser has some gap with opening at least $S_f$.
Such a gap has an internal attaining edge since a mark at that slope
would be joint. Thus the folded loser cannot advance either.
Delay of the first completing layer of the virtual winner requires
a contact at or above $S_f$, with both arms satisfying $C_s$.
If two points are lost and the fold has not changed, both ordinary
answers must change. Virtual comparisons are strict almost surely.
The argument allows ties in the actual decisions.
\end{proof}

\subsection{Bounding a mark or a contact}
Put $T_i=E_i e^{is}$ at slope $s$. A necessary event for a left
entry, indexed by the exterior label $-d$ with $d\ge1$, will be
\begin{equation}\label{offset:left}
 E_k\le x_0^{k+d}E_{-d}
 \quad\text{for }0\le k\le13\ \text{and for some }k\in\{14,15,16\}.
\end{equation}
For a right entry from an actual exterior label $j\ge36$, the
necessary event at some $s\ge s_0$ is
\begin{equation}\label{offset:right}
 C_s,\qquad T_j\le \max_{14\le k\le g} T_k ,
 \qquad g=\text{rightmost clean central gap}.
\end{equation}
Here $g$ equals 15 or 16. The actual exterior variable in each
event is tested against only the indicated virtual piece.

To see these alternatives, suppose the two endpoints are tied
across a clean virtual gap at the contact slope. For a left
exterior endpoint and an internal right endpoint, the prefix
through 13 precedes that internal label. If the label is past
16, replace it by label 15, which precedes it by cleanliness of a
second-half gap. This gives~\eqref{offset:left} since $x\le x_0$.
For an internal left endpoint and an exterior right endpoint the
internal one is at most $g$. The maximum through $g$ is attained
after a clean first-half gap, hence at some $k\ge14$.
This proves~\eqref{offset:right}. If both endpoints are exterior,
compare their common tilted time with $T_{15}$. For a common time
at least $T_{15}$ use the clean first-half gap to obtain
\eqref{offset:left} with $k=15$. Otherwise use~\eqref{offset:right}.
This is the role of the intervening label in Figure~\ref{offset:pivot}.
All these implications preserve the requirement on the partner
when present.

For a virtual mark, any attaining edge entering from the left
satisfies~\eqref{offset:left} with its virtual exterior label, even
if the other endpoint is exterior, since the gap is clean in
that very sample. For a right attaining endpoint $j\ge36$ the
opening gap must be $g=15$ or $16$. No later central gap can be
clean at this crossing, since $j$ is the earliest label after
the opening gap and lies beyond all four. The first half has
already opened, so the left attaining index is at least 14.

\subsubsection*{The left entry}
Let $Y$ have density $y e^{-y}$ on the positive half-line and set
\[
 \Phi_d=\E\prod_{k=0}^{13}(1-e^{-x_0^{k+d}Y}),\qquad
 A_* =x_0^{15}(1+x_0+x_0^2)
 \left(\Phi_1+x_0\Phi_2+x_0^2\Phi_3+
                  \frac{x_0^3\Phi_4}{1-x_0}\right).
\]
For either sample, the sum of the probabilities of~\eqref{offset:left}
over $d$ is at most $A_*$. Condition on $E_{-d}=y$ and use the
product for the fourteen prefix labels. A union bound on the last
three labels contributes at most $y x_0^{14+d}(1+x_0+x_0^2)$,
so the extra $y$ changes the exponential density to that of $Y$.
The sequence $\Phi_d$ decreases. This proves the bound and also
bounds the cost with a partner requirement.

\subsubsection*{The right entry}
Use $\lambda=x/(1-x)$ and $\eta=1/(1-x)$ as in
Section~\ref{block:flux}. Put
\[
 M_g=\max_{k\le g} E_k x^{g-k},\qquad
 H_g=\E\big[\lambda M_g\ind_{\{g\ {\rm clean}\}}
       \ind_{\{13\ {\rm or}\ 14\ {\rm clean}\}}\big],\quad g=15,16,
\]
on the virtual arm. Define
\begin{align}
 W_*&=\int_0^{x_0} x^{18}(21+\eta)(H_{16}+xH_{15})\dd x ,
 \label{offset:w}\\
 F_*&=\int_0^{x_0} x^{18}(21+\eta)(H_{16}+xH_{15})C(x)\dd x ,
 \qquad G_* =x_0^{36}(1+36/20)W_* .\label{offset:f}
\end{align}

\begin{lemma}\label{offset:variation}
The probability of a virtual right mark and the sum over $j$ of
the probabilities of~\eqref{offset:right} are each at most $W_*$.
Imposing $C_s$ on the partner at the same slope gives $F_*$ for
the virtual mark and for the sum restricted to actual $j$ outside
the partner piece. For actual $j\ge72$ the sum without any partner
requirement is at most $G_*$.
\end{lemma}
\begin{proof}
For a virtual mark at $g$ with right attaining label $j$, the crossing
formula~\eqref{block:cross} gives an upper density per unit slope
\[
              (j-14)x^{j-g} H_g/\lambda .
\]
Indeed the length is at most $j-14$, and given cleanliness at $g$
the first right index has mass $x^{j-g}/\lambda$. Whether 13 or 14
is clean then depends only on the order through $g$.

For an actual exterior variable $E_j$ condition on the virtual arm.
The threshold for $E_j$ in~\eqref{offset:right} is zero while $C_s$
fails, and otherwise equals
\[
                   V(s)=\max_{14\le k\le g} E_k e^{-(j-k)s}.
\]
It has only upward jumps, is piecewise smooth and tends to zero.
Its supremum for $s\ge s_0$ is bounded by its total decrease along
the smooth pieces. This remains true if the threshold is set to
zero until the partner has both halves open. The exponential
distribution function is bounded by its argument. Wherever
the threshold is positive its rate of decrease is at most
$(j-14)V(s)$. On the piece with rightmost gap $g$ it is bounded
in value by $x^{j-g}M_g$. Keeping cleanliness of $g$ and the
first-half requirement, then taking expectations, gives the same
integral upper bound as for a virtual mark. For the extra partner
condition the expectation acquires a factor $C(x)$ by independence,
provided the actual exterior variable is outside that partner.
The virtual statement always has this independence.

Sum over $j\ge36$. For $g=16$ the geometric sum of
$(j-14)x^{j-g}/\lambda$ is $x^{19}(21+\eta)$.
For $g=15$ there is one extra factor $x$.
Use $\dd s=-\dd x/x$. Starting at $j=72$ instead multiplies the
integrand by $x^{36}(1+36/(21+\eta))$, proving the last bound.
\end{proof}

\subsection{Paying for a reversal}
We will verify the following bounds in units of $10^{-6}$.
\begin{equation}\label{offset:num}
\begin{array}{c|rrrrr}
 & C(x_0)&A_*&W_*&F_*&G_*\\\hline
\text{upper bound}&3631&23&1030&42&2
\end{array}
\end{equation}
Write $a_0,w,f,g_0$ for these last four upper bounds, with the
factor $10^{-6}$ included. Under $\Q$ the probability of awarding
a point regardless of the answer is at most $C(x_0)+a_0+w$ on each
arm. Under $\Palt$ the expected deletion from a block is at most
$2(C(x_0)+2a_0+w+f)$. We may thus take $e=0.0048$ and $L=2e$ in
Lemmas~\ref{pairs:upper} and~\ref{pairs:lower}.

On the same space, independently for each block, couple the modified
score to an integer $B_b$ above it under $\Q$ or below it under
$\Palt$. Its law is a mixture of $A_e,B_e$ or $A^L,B^L$,
respectively, in those lemmas. This is possible by the stochastic
orders in their proofs, using an extra independent uniform within
each atom of the score's distribution. In particular $B_b$ depends
only on the virtual block and this extra uniform, given the fold in
the null case. Put $B=\sum_b B_b$ and use the signed distances
\[
 d=77-B\quad(\Q),\qquad d=B-76\quad(\Palt).
\]
The comparison already pays the probability of $d\le0$.
For $d>0$, an error requires at least $d$ adverse points relative to
the block scores $B_b$. Only blocks with $B_b\le1$ under $\Q$
or $B_b\ge1$ under $\Palt$ can supply them. Call these blocks eligible.

\subsubsection*{Near entries.}
Index the 132 physical pieces from left to right. For piece $i$
let $X_i$ indicate that~\eqref{offset:right} holds for some actual
$j\in[36,71]$ in local coordinates. Its probability is at most $w$.
It depends on the virtual piece and at most the next 36 actual
labels. These labels meet at most one other piece, the next in
physical order. In particular $X_i,X_k$ are independent for
$k\ge i+2$, since the fresh extensions are independent and the
physical labels used are disjoint. This assertion is about the
unrestricted indicators, before asking for eligibility. It holds
under sharing too, since a single $X_i$ uses no partner condition.

\subsubsection*{Other charges.}
Use a sum of nonnegative indicators, counting repetitions if
specified. Charge each actual left event~\eqref{offset:left} and
each far right event~\eqref{offset:right} with $j\ge72$ once under
$\Q$ and twice under $\Palt$. Under $\Palt$ also charge a near
right event a second time when the partner has both halves open
at the same slope. For this second charge take the union over
the near labels. Only the innermost left piece can reach its own
partner with a near right entry. Indeed the distance to the partner
is at least $1+72k$ with $k$ comparisons closer to the center.
For that one piece use $w$ instead of the joint bound. The expected
sum of all these other charges, before eligibility, is at most
\begin{equation}\label{offset:Y}
 y_{\Q}=132(a_0+g_0),\qquad
 y_{\Palt}=264(a_0+g_0)+132f+w .
\end{equation}
Each individual charge uses at most two blocks. For a distant
label this counts the block of that label if any. For a near
joint charge the partner is already in the touched block.

Write $X'_i$ for $X_i$ restricted to an eligible host block,
$X'=\sum_i X'_i$, and $Y'$ for the other charges with the same
restriction. By Lemma~\ref{offset:contact} the adverse points are
bounded by $X'+Y'$. In particular, loss of two points with just
one near entry and no other contact requires the joint charge.
On the ordered list of physical pieces let
\[
              Z'=\sum_{i+2\le k} X'_iX'_k.
\]
Then $X'\le2+Z'$, since the leftmost selected piece pairs with
all but at most one of the other selected pieces. Define functions
on the integers, assigning zero outside the indicated ranges,
\[
 v_1(d)=1/d\ (d=1,2),\qquad v_2(d)=1/(d-2)\ (d\ge3).
\]
An error on the side $d>0$ has indicator at most
\begin{equation}\label{offset:weight}
        X'v_1(d)+Y'(v_1+v_2)(d)+Z'v_2(d).
\end{equation}
Indeed an error needs $X'+Y'\ge d$ for $d=1,2$, and
$Z'+Y'\ge d-2$ for $d\ge3$.

\subsubsection*{The untouched scores.}
For a nonnegative function $v$ and $k=2,4$ let $J_k(v)$ be
the largest expectation of $v(d)$ when $k$ block scores are
fixed with total in $[0,2k-1]$ under $\Q$ or $[1,2k]$ under
$\Palt$, and the remaining scores have any product of the
two corresponding endpoint laws. Compute $d$ including the
fixed total. For any term of~\eqref{offset:weight}, condition
on every block used in its indicator, including the eligibility
check, and on any spare actual labels that enter. Pad this
deterministic set to $k$ blocks, two for single charges and
four for pairs. On the event being charged at least one fixed
block is eligible. The other scores still have independent
mixture laws. Expanding their product bounds the conditional
expectation of the weight by $J_k(v)$.

Let $P_0$ be the largest probability of $d\le0$ over 66 endpoint
laws. Taking expectations and then dropping eligibility from
indicator probabilities proves an error bound of
\begin{equation}\label{offset:risk}
 P_0 +132w J_2(v_1) + y J_2(v_1+v_2)+8515w^2 J_4(v_2),
\end{equation}
where $y$ is from~\eqref{offset:Y}. Here
$8515=\binom{132}{2}-131$ counts the nonadjacent pairs. This
argument uses no independence between a disturbance and the score
in any block it touches.

\subsection{Evaluation by rational inequalities}\label{offset:arithmetic}
We detail the bounds so that the small remaining margin can be
checked without simulating any clocks. Use $u_h$ of~\eqref{pairs:product},
and let $\widetilde u_h$ in this subsection denote the same integral with one
extra factor $z$. Set $p=u_\infty$, $m_h=\widetilde u_h-u_h$,
$A=\widetilde u_\infty-p$. For a maximum over $h$ consecutive clocks just
before the residual tail, $\lambda M$ has distribution function the
product in~\eqref{pairs:product} in the corresponding gap units.
Integrating $e^{-z}$ and $ze^{-z}$ from that maximum to infinity
gives the clean probability and the sum of that probability and
the clean first moment. This proves the formulas for $m_h$ and $A$.

For a pair of required clean gaps distance $h$ apart put
\[
 D_h=x^h u_h A + m_h p .
\]
This is the expected scaled last time at the second gap times the
joint indicator. At the first clean gap the residual race is fresh.
Its elapsed time starts from the previous maximum, rescaled by
$x^h$, which gives the first term. The fresh contribution gives
the second. Thus for $h=2,3$,
\begin{equation}\label{offset:mom}
 H_{13+h}=D_h+D_{h-1}
       -\big(x^{h-1}u_{h-1}D_1+m_{h-1}p u_1\big).
\end{equation}
The subtraction requires all three gaps $13,14,13+h$ clean.

Expand the $h$ factors of~\eqref{pairs:product}. For an extra power
$z^b$, $b=0,1$, each term has sign given by subset parity and
denominator $(1+\sum_{i\in I}(1-x)x^{-i})^{1+b}$. Similarly
$\Phi_d$ uses $b=1$ and weights $x_0^{k+d}$. Round each signed
term outwards on the $10^{-22}$ grid. For the infinite products
use $h=12$. Bound the omitted mass by a union bound over failures.
For each of indices 13 through 19 retain the first five factors
and the exponential $e^{-z}$, adding the failure rate to the
denominator base before expansion. For all later indices replace
the first five factors by their linear upper bounds and drop
$e^{-z}$. Integration and geometric summation give the remaining
bound
\[
     \frac{(5+b)!\,x^{20(6+b)-15}}
          {(1-x)^{1+b}(1-x^{6+b})}.
\]

On $0<x\le1/2$, $H_g\le\exp(-1)$
by conditioning on the prefix and using $z e^{-z}\le\exp(-1)$
for $z\ge0$. Hence $H_{16}+xH_{15}\le1$ there.
For both integrals use the upper bound $23(1/2)^{19}/19$
on that part. On $[1/2,13/16]$ use panels of width $1/2048$.
Each $u_h,\widetilde u_h$ decreases with $x$ by its integral representation,
including the two limits. Bound each difference by subtracting
opposite endpoints, clipping lower bounds for nonnegative moments
at zero. Use ordinary interval operations in~\eqref{offset:mom}.
Take $C$ at the left endpoint by~\eqref{pairs:both} with exact
$u_1,u_2,u_3$ and an upper $p$. Use $\eta$ at the right endpoint
and integrate $x^{18}$ exactly. Round each upper contribution
up on the same grid. This gives~\eqref{offset:num}.

For the count calculation, multiply integer polynomials after
clearing denominators. For $k$ fixed blocks, check all $67-k$
multiplicities of one endpoint law, and all $2k$ allowed totals
if $k>0$. The following entries are rounded up. The last column
uses the unrounded rational count calculations in~\eqref{offset:risk}
and the rounded costs of~\eqref{offset:num}.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Law & $P_0$ & $J_2(v_1)$ & $J_2(v_1+v_2)$ & $J_4(v_2)$ & Total\\
\midrule
$\Q$ & .03791594 & .03576988 & .20249912 & .22327574 & .04546443\\
$\Palt$ & .03479606 & .04472538 & .23207176 & .21291987 & .04585766\\
\bottomrule
\end{tabular}\end{center}
This proves Theorem~\ref{offset:main}. The argument gives a sufficient
separation, and leaves open what can be gained by overlapping the
retained pieces.

\FloatBarrier

\subsection*{What other comparisons can buy}
The proof spends most of the line on distance between predictions.
At the same time it ignores the sizes of the two subtrees and
the order information implicit in their shapes. How much can we
gain by using nearby comparisons? The alternatives below give two
ways to change the test. One protects individual answers. The
other learns a distribution on blocks, which is useful when the
number of groups is large.

\clearpage
\appendix
\section{Tests using blocks of consecutive groups}\label{sec-2}
The four appendices treat alternative decisions. Appendix~\ref{sec-5}
estimates the cost of exterior crossings without using the
distance to the score cutoff. Appendix~\ref{sec-6} instead
requires evidence that a losing group was shielded on both
sides. Appendix~\ref{sec-7} uses the entire order visible in
each block. Only its limiting rate and the asymptotic local test
below use information estimates from \cite{grouping}.

\subsection{Two ways to use the blocks}\label{block-s1}
For general width $k$ use $q=\lfloor(n-1)/(2k)\rfloor\ge1$
complete groups. In Section~\ref{pairs-s1} replace the two
indices of group $i$ by $(i-1)k<j\le ik$ and omit the remaining
layers near the center. Keep $A,C$ for the two lists and $T,U$
for their trees. Write $R,S$ for the two within-list rankings.
The line ranking pools both arms. All design choices are made
before inspecting either record. Use natural logarithms.

\subsubsection*{A finite comparison}
Group into blocks of $m$ consecutive groups, with one
unused group between successive blocks. Start at the outside.
For now take $t=\lfloor q/(m+1)\rfloor$ blocks.
With $m$ even, predict that the earlier of the two middle
groups on the fold beats the other on each arm. Credit a
correct prediction only if the later ordinary group has
an earlier group on each side within its block on that arm.
Write $H_{\rm p}$ for the number credited out of $2t$. Our test
reports
\begin{equation}\label{block:pv}
 p_{\rm dir}=
 \begin{cases}
 1,&H_{\rm p}\le t,\\
 4^{-t}\displaystyle\sum_{j=H_{\rm p}}^{2t}\binom{2t}{j},&H_{\rm p}>t .
 \end{cases}
\end{equation}

\begin{theorem}[Paired directions]\label{block:dir}
For every width $k$, even $m\ge4$ and $0\le u\le1$,
\[
 \Q\{p_{\rm dir}\le u\mid C\}\le u .
\]
The test at $u=1/20$ has power at least $19/20$ under
$\law$ throughout the following ranges.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Width $k$ & Span $m$ & Blocks at least & Labels sufficient
 & Required hits at first count\\
\midrule
1&198&60&$23{,}881$&70 of 120\\
2&206&144&$119{,}233$&159 of 288\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

For width one the stronger support test in \cite{grouping} has
no misses at the same size with just 253 labels. Already at
width two every pair of trees has positive probability
under $\law$ \cite{grouping}. The second row gives a sufficient
size in this case. We expect the bounds to be conservative.

\subsubsection*{A test that uses the whole block}
For growing widths there is a test by rotation \cite{timing}.
Can we attain the information rate at fixed width
while retaining a finite conditional guarantee? We give a
positive answer with a qualification about the sample sizes
needed to learn a distribution on trees.

\begin{theorem}[All fixed widths]\label{block:inf}
For each of the five observations in the table, the
statistic $\evid$ of Section~\ref{block:empirical} is positive
and satisfies $\E_\Q(\evid\mid\text{fixed side})\le1$
at every size. The same formula works for every width.
\begin{center}
\begin{tabular}{@{}llc@{}}
\toprule
Observation & Fixed side & Rate $f$\\
\midrule
$T,U$ & fold & $i_k$\\
$T,S$ or $T,C$ & fold & $j_k$\\
$R,U$ or $A,U$ & line & $l_k$\\
\bottomrule
\end{tabular}
\end{center}
At each fixed $k$ as $q\to\infty$,
\[
 \frac1q\log\evid\longrightarrow f\quad\text{in }L^1(\law),
 \qquad
 \law\{\log\evid<q(f-\eta)\}\le e^{-c q}
\]
for every fixed $\eta>0$ and all sufficiently large $q$,
with $c=c(k,\eta)>0$. Here $f$ is the optimal negative log
false-positive probability per group at any fixed power in
$(0,1)$. The same rate is attainable by thresholding this
one statistic when the allowed miss probability $\epsilon_q$
is at most $1/2$ and $\log(1/\epsilon_q)=o(q)$.
\end{theorem}

In particular one may report $\min(1,1/\evid)$ as a
conditional $p$-value without knowing $f$. Finding the
threshold for a specified power is a separate question.
The fixed side may include its full times even when the
test uses only ranks or a tree from that side. The two
tests require neither a new race nor a distributional
table of tree shapes.

The paths to the two ends of a block control both tests.
For the protected count they imply the conditional guarantee
directly. For the whole block they specify which extra
comparisons suffice to reconstruct the tree. We use the
information limits in \cite{grouping} only for
the asymptotic arguments. Finite power estimates use the
stationary probabilities of Section~\ref{block:arm} and
bounds at the ends of a block.

\subsection{What can the exterior change?}\label{block-s2}\label{block:protection}

\subsubsection*{Disjoint labels}
For each block retain, separately on each arm, the $mk+1$
labels spanning its $mk$ gaps. A missing group gives disjoint
sets of labels even at width one. The two innermost pieces
also have disjoint labels. More precisely we may use
\begin{equation}\label{block:budget}
 t=\left\lfloor\frac{q+\xi}{m+1}\right\rfloor,\qquad
 \xi=0\quad\text{or}\quad
 \xi=\ind_{\{n\ge2kq+2\}} .
\end{equation}
In the second convention one extra gap suffices instead of
a last guard group. If $n=2kq+1$ and the last group is used,
the two innermost segments would share one label. We do
not allow this. The results hold with either convention.

Recompute \eqref{pairs:open} using only a block's retained labels
on the same arm. Then apply the same clamping, grouping
and folding. Denote these \emph{latent} times by a circle.
When comparing an ordinary tree with its latent version,
take a tree separately on each physical arm of the block.
Every latent time is at most the corresponding actual time.
The latent blocks on a given side are iid. Under $\Q$ they
remain so given the entire opposite record.

\subsubsection*{Two paths}
In any one observed block row mark the positions that win a
prefix or a suffix, including the endpoints. These are the
paths in its tree from the root to the first and last
positions. Let $M$ consist of the marked set and the root.
For the line record the two such messages separately.

\begin{lemma}[Protection]\label{block:keep}
Almost surely, in each of the three rows every unmarked
entry keeps its time when recomputed. The latent tree and
$M$ determine the observed tree.
\end{lemma}
\begin{proof}
Positive times in each list are almost surely distinct.
For instance, conditional on the attaining edges, equality
of two different slopes is on a null hyperplane. A single
edge cannot attain at two gaps $j<j'$ at the same slope
unless an intermediate label has the common tilted height.
At that slope each gap would separate the entire left
part from the right, pinning the intermediate height from
both sides. The same argument works after restriction.

Zeros are unchanged by monotonicity and clamping. For an
unmarked entry of positive time $b$ there are winners
strictly earlier on its left and right. Fix a slope $s<b$
sufficiently close to $b$ for these two winners to be
clean. On the line pick a clean gap in each winning
group. Every gap in the intervening target group is
dirty. An inverted edge across it cannot pass either
clean gap. It therefore remains an inversion after
restriction. On the fold pick a \emph{pair} of clean gaps
in each flanking group. On each layer of the target at
least one of its two gaps is dirty. The same reasoning on
that arm preserves the inversion. This proves the lower
bound $s$ on the latent time. Let $s$ increase to $b$.

For reconstruction, the prefix minima run up to the root
in decreasing priority, the suffix minima away from it in
increasing priority. Each open interval between successive
marked positions is later than both its endpoints and its
tree is a restriction of the latent tree. Put these trees
back in the slots of the two paths. Equivalently, give all
marked positions earlier priority than the interiors,
starting with the root and respecting both paths, then
give each interior its latent order. This preserves the
first position in every subinterval.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.13cm,y=0.87cm,font=\small]
\foreach \x in {2,4,5,7,8}{
 \fill[pine!9,rounded corners] (\x-.43,-.39) rectangle (\x+.43,.38);}
\foreach \x/\y in {1/2,2/1,3/3,4/1,5/2,6/4,7/2,8/1,9/3,10/2}
 \coordinate (v\x) at (\x,\y);
\foreach \x/\y in {1/2,3/5,5/4,9/7,7/8}
 \draw[deep!58,thick] (v\x)--(v\y);
\draw[rust,line width=1.4pt] (v1)--(v3)--(v6)--(v9)--(v10);
\foreach \x in {1,3,6,9,10}
 \node[circle,fill=rust!9,draw=rust,inner sep=1.4pt,
       minimum size=5.7mm,text=rust] at (v\x) {\x};
\foreach \x in {2,4,5,7,8}
 \node[circle,fill=white,draw=pine,inner sep=1.4pt,
       minimum size=5.7mm,text=pine] at (v\x) {\x};
\foreach \x/\t in {1/6,2/9,3/3,4/8,5/7,6/1,7/4,8/10,9/2,10/5}
 \node at (\x,0) {$\t$};
\node[anchor=east,deep] at (.52,0) {Rank};
\node[rust,anchor=west] at (1,4.03) {Two paths to the ends};
\draw[pine,thick] (3,-.55)--(3,-.7)--(6,-.7)--(6,-.55);
\node[pine] at (4.5,-1.04) {Protected interior};
\end{tikzpicture}
\caption{Nodes show positions. The bottom row gives one
realizing order. Positions 3 and 6 beat both 4 and 5, so
the entire comparison at 4 and 5 survives. The message is
the set $\{1,3,6,9,10\}$ with root 6. The order between
positions 3 and 9 need never be given.}\label{block:paths}
\end{figure}

The distinction between observed and latent paths matters.
For example, in a three-entry restriction the
actual times in common units can be
$(420,18433800,202909980)$ and the recomputed times are
$(0,553980,0)$. The middle entry changes even though
it lies off both \emph{latent} paths. And the two-entry
restriction $(0,45780)$ becoming $(0,0)$ shows why an
earlier entry on just one side does not protect a time.

\subsection{Small tests}\label{block-s3}

\subsubsection*{Paired directions}
If the ordinary loser is unmarked, it keeps its time and
the winner can only get earlier. Thus every credited
comparison agrees with its latent counterpart. In a tie
the list order remains the same. This argument is valid
even though which comparisons receive credit depends on
the entire record.

Under $\Q$ condition on the fold. Let $p$ be the probability
that the physically first of the two central groups wins
in a latent ordinary segment. It is the same on both sides
because the physical segments have the same law. Each
prediction points in opposite physical directions on the
two arms. Consequently the latent number correct per block
is a sum of two independent indicators with chances $p,1-p$.
These sums are independent over blocks.

\begin{lemma}\label{block:fair}
For integer $h>t$, the chance that the total number of
latent matches reaches $h$ is maximal at $p=1/2$.
\end{lemma}
\begin{proof}
Subtract one per block. Each step is now $-1,0,1$ with
probabilities $v,1-2v,v$ where $v=p(1-p)\le1/4$. The sum
has a symmetric mass function decreasing away from zero.
Indeed convolution preserves this property, by writing
each such law as a mixture of uniform laws on centered
integer intervals and counting overlaps. Differentiate
the tail at $d=h-t\ge1$ in $v$. The result is $t$ times
the mass at $d-1$ minus $t$ times the mass at $d$ for the
other $t-1$ steps, hence nonnegative. At $v=1/4$ the
uncentered count is fair binomial with $2t$ trials.
\end{proof}

Together with the pointwise bound on $H_{\rm p}$ this proves the
finite level assertion of Theorem~\ref{block:dir}. Using identical
physical predictions on both arms would be unsafe. With
three blocks and a hypothetical bias of $9/10$ toward the
prediction, the probability of six successes would be
$(9/10)^6$, far above $1/64$. The bias illustrates what
the comparison argument must allow.

\begin{example}\label{block:small}
Take $k=2$, $n=58$, $q=14$, $m=4$ and the second convention
of \eqref{block:budget}. Give \emph{each} arm the same pattern from the
outside in, with guards of priority 8.
\[
  (1,2,4,3),\ 8,\ (1,2,4,3),\ 8,\ (1,2,4,3).
\]
At each layer of a group set the raw gap time equal to its
displayed value plus a distinct perturbation in $[0,1)$.
Use 9 in the central gap. These orders are realizable.
The inverse for signed slopes \cite[Theorem~1.1]{cuts} anchors one
height and adjusts a translation between the two pieces
at each least gap to produce its prescribed crossing.
Strict comparisons persist on an open set of
heights. The fold picks the second of each four. Both
third positions lose and are protected, giving six
credits and $p_{\rm dir}=1/64$. Omitting the extra gap
allowance leaves only two trials per arm and $p=1/16$.
The example establishes attainability, without a power
assertion at this size.
\end{example}

\subsubsection{A binary test for any fixed width}\label{block:winners}
An alternative asks about the first cut in a short interval.
Choose an odd number $h\ge3$ and a positive integer $d$.
Use span $m=h+2d$. In the middle $h$ groups put a target
where the middle group wins on the fold, one question per
block. In the same interval the latent ordinary answer
is one if the middle group wins on \emph{both} arms. On
an arm with the whole middle interval unmarked we know the
answer on that arm. For other arms leave the answer unknown.
Count an ordinary success as certain when both answers are
known yes, and as possible when neither is known no.

Of $t$ blocks suppose $y$ are targets. Let $a$ be the number
of certain successes on targets, $b$ the number of possible
successes among the other $t-y$ blocks. Report
\begin{equation}\label{block:fisher}
 p_{\rm win}=
 \frac{\displaystyle\sum_{j\ge a}\binom yj
                  \binom{t-y}{a+b-j}}{\binom t{a+b}},
\end{equation}
with out-of-range coefficients zero.

\begin{proposition}\label{block:win}
Formula \eqref{block:fisher} is valid conditionally on the entire
fold at every size. For each fixed $k$ there are finite
$h,d$ and $c>0$ such that
$\law\{p_{\rm win}>e^{-c q}\}\le e^{-c q}$ for all
sufficiently large $q$.
\end{proposition}
\begin{proof}
Under $\Q$ given the fold the latent bits are iid. Given
their sum the successful positions are uniform. The ordinary
upper hypergeometric tail is valid for these bits. Adding a
success on a target cannot increase that tail, and adding
one elsewhere cannot decrease it. Couple consecutive totals
by extending an initial segment of a uniform permutation.
The number of target successes goes up by zero or one.
Thus \eqref{block:fisher} takes the worst completion, requiring
no hypothesis on the pattern of unknown bits.

Use the stationary arms of Section~\ref{sec-3}. The three
central wins have joint probability at least $1/(256kh^2)$
for all sufficiently large odd $h$ \cite[Section~5.2]{grouping}.
For clarity, take a slope where the one-gap clean
probability is $1/(8kh)$. Given a specified clean gap
the chance of any other one in the window is at most
$1/2$ for large $h$ by the excess renewal bound of
\cite[Section~5.1]{grouping}. Match the unique clean gaps of
the two arms at any one of the $k$ central layers.
The product of the ordinary and folded win probabilities
is at most $8/h^3$. Indeed the two ordinary rows are
independent, and two centered wins in one row must be
separated by at least $(h+1)/2$ positions. This argument
also applies when $k=1$.

Choose $h$ so that there is a strict gap. At fixed $h$
the probability of a marked site in either ordinary core
tends to zero as $d$ increases. The stationary process is
ergodic, with positive times and positive chance of a time
below any positive bound. Thus lower values occur on
both sides of each site. Increase $d$ until the strict gap
persists with the pessimistic completion. More explicitly,
in the limiting frequencies
\[
                a/t-(y/t)(a+b)/t>0.
\]
For fixed windows all these frequencies concentrate
exponentially around their stationary values under $\law$,
as recalled in Section~\ref{block:rates}. The upper
hypergeometric tail is then exponentially small. To see
this directly, reveal the $a+b$ sampled positions one by
one. Conditional expectations of the final count given a
hit or miss at the next draw differ by at most one.
The exponential martingale bound for increments of conditional
range one gives an upper tail at displacement $\Delta$ of at
most $\exp(-2\Delta^2/(a+b))$ when $a+b>0$. Adjust $c$
to cover both errors.
\end{proof}

This proof gives a choice in principle. It offers little
guidance for a short record. With three central groups,
one group on each side and eight blocks, four target
successes and no possible control successes give $1/70$.
At width two, 190 labels suffice to fit this pattern.

\FloatBarrier
\section{Bounds from exterior crossings}\label{sec-5}
\subsection{Using all hits at a longer spacing}
Here we compare the rule of Theorem~\ref{offset:main} with
two estimates that control changes without using the score
margin.

Take the first $t$ successive blocks of $m$ groups, leaving a guard
group after each one, with $m$ even and $n\ge4t(m+1)+1$. For
$b=0,\ldots,t-1$, put $i=b(m+1)+m/2$. Ask whether $i$ or $i+1$
is earlier in the fold. Predict this same group on the left and on
the right. Score each correct answer. Call the sum $H$.

\begin{theorem}[A fixed decision]\label{pairs:short}
At width two, take $m=44$ and $t=66$. For all $n\ge11{,}881$,
\[
 \Q(H\ge77\mid U)\le0.04587938,\qquad
 \Palt(H<77)\le0.04951932.
\]
The first bound holds for every folded tree of positive probability,
and even given the complete folded times. The second averages over
the shared clocks.
\end{theorem}

The theorem uses the three bits in Section~\ref{sec-1} at
$i=22,67,\ldots,2947$. Its proof below gives a separate
comparison bound. Theorem~\ref{offset:main} also applies
at this spacing and, for example, at $22+35(b-1)$ when
$n\ge9{,}261$. Use only one prespecified design.

Number the $2m+1$ labels of each physical piece from $0$ through
$2m$. These labels span the $2m$ gaps of that piece. The guard
groups make all $2t$ pieces disjoint.

Give these pieces the independent extensions of
Section~\ref{pairs:counts}. The central gaps follow labels
$m-2,\ldots,m+1$ in each piece.

\subsubsection*{A longer buffer}
For comparison we first discard the information about which
exterior crossings matter. Fix a floor $s_0$ with $x_0=e^{-s_0}$.
An inverted pair at distance $d$ has probability $x_0^d/(1+x_0^d)$.
A pair entering these gaps from one end has distance $m+u+v$,
$u,v\ge0$, indexed by the two endpoint distances from their nearest
admissible positions. The sum of the upper bounds from that end is
\begin{equation}\label{pairs:beta}
                     \cB(x_0)=x_0^m/(1-x_0)^2 .
\end{equation}
With probability at least $1-8t\cB(x_0)$ there is no such inversion
from either end of any actual or virtual piece at $s_0$. On that
event actual and virtual central times agree after replacing times
below the floor by the floor. This passes through minima and maxima.

Under $\Q$ mark $S\le s_0$ unsafe on each arm. If $S>s_0$ the
ordinary winner is unchanged, so Lemma~\ref{pairs:upper} applies with
$e=C(x_0)$, plus the exterior error. Under $\Palt$ delete each
virtual hit with $S\le s_0$ on the corresponding arm. For a retained
hit, the folded losing group opens no earlier than $S$, since each
layer must open on that arm. Clipping preserves the two decisions.
Lemma~\ref{pairs:lower} therefore applies with $L=2C(x_0)$, again plus the
exterior error. The two floors can differ as the statistic uses
neither.

\begin{proposition}\label{pairs:buffered}
With $m=68$, $t=59$ and $n\ge16{,}285$, the rule $H\ge69$ has
conditional size at most $0.04835606$ and average miss probability
at most $0.04989713$.
\end{proposition}
\begin{proof}
Use $x_0=204/256$ under independence and $206/256$ under sharing.
For the former, $C\le0.006239$ and $8\cB\le0.0000382030$.
For the latter, $C\le0.004807$ and $8\cB\le0.0000802202$.
Checking the 60 products in each case gives upper tails at 69 of
at most $0.04610208$ under independence and lower tails at 68
of at most $0.04516414$ under sharing. Add the respective
$8t\cB$ bounds, rounding only at the end. Section~\ref{pairs:arithmetic}
gives the arithmetic.
\end{proof}

The first bound charges for every exterior inversion
above a fixed slope. For shorter blocks this is too costly.
An inversion that can affect a central decision must reach
a gap which is already open in the comparison sample.
We exploit that constraint at the very slope of the crossing.

\subsection{When does an exterior edge matter?}\label{pairs-s4}\label{pairs:proofgeometry}

An exterior edge has at least one endpoint outside a piece.
Its slope $D$ is the quotient in \eqref{pairs:open}. We use $D$ for
an edge only in this subsection and the next. An edge crosses a
gap when its endpoints are on opposite sides of the gap. Call
an arm \emph{witnessed} if some virtual central time above $s_0$
is attained by an exterior edge. This is a property of that
virtual arm alone.

\begin{lemma}[A necessary contact]\label{pairs:touch}
Under $\Q$, give a virtual answer a point whenever $S\le s_0$
or its own arm is witnessed. Under $\Palt$, delete a correct
virtual answer whenever its own $S\le s_0$ or \emph{either}
arm is witnessed. If an actual answer gains a point over
the upper comparison under $\Q$, or loses one from the lower
comparison under $\Palt$, some actual exterior edge has the
following properties.
\begin{enumerate}
\item Its slope $D$ is at least the virtual time $S>s_0$
of the scored arm, so that both central groups on that arm have
opened by $D$.
\item It crosses a central gap that was already clean in the
virtual arm it hits at a slope strictly below $D$.
\end{enumerate}
Under $\Q$ it hits the scored arm. Under $\Palt$ it can hit the
opposite arm of the same block.
\end{lemma}
\begin{proof}
In the absence of a witness, every virtual central gap opening
above $s_0$ has an internal attaining edge. The actual opening
there can only be later or equal. In particular a virtual
ordinary loser at time $S>s_0$ cannot get earlier. If the
ordinary decision changes, the gap first opening the virtual
winning group is delayed until at least $S$. Its actual
attaining edge must be exterior and satisfies both assertions.

For a retained virtual hit under $\Palt$ the folded loser
opens at a time $S_f\ge S$. Every layer of that loser has
at least one gap with virtual time at least $S_f$. Both arms
are unwitnessed, so this lower bound persists. If the fold
decision changes, take the layer first completing the virtual
winning group. Both gaps there opened strictly before $S_f$.
At least one is now delayed until $S_f$ or later, providing
the required edge. A lost point requires at least one of the
two decisions to change.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.91cm,y=.76cm,font=\small]
\foreach \shift/\f/\t/\name in {0/8/8/Before,7/1.5/2/After}{
 \begin{scope}[xshift=\shift cm]
 \node[anchor=west] at (-.25,3.53){\panel{\name}};
 \fill[deep!7,rounded corners] (1.38,0) rectangle (3.34,3.08);
 \fill[pine!9,rounded corners] (3.45,0) rectangle (5.41,3.08);
 \foreach \y/\n in {2.58/Scored,1.64/Other,.54/Pair}
     \node[anchor=east] at (1.34,\y){\n};
 \foreach \x/\i/\j/\k in {1.86/1/5/5,2.87/10/6/10,3.94/2/\f/\t,4.94/3/9/9}{
   \draw[deep!32,thick] (\x,2.58)--(\x,1.64);
   \foreach \y/\z in {2.58/\i,1.64/\j}{
     \node[draw=deep!55,fill=white,circle,minimum size=5mm,inner sep=.8pt]
           at (\x,\y){\z};}
   \node at (\x,.54){\k};
 }
 \draw[rust,very thick] (3.94,1.64) circle[radius=3.4mm];
 \end{scope}
}
\draw[rust,line width=1.3pt] (1.62,.19)--(2.1,.19);
\begin{scope}[xshift=7cm]
 \draw[rust,line width=1.3pt] (3.70,.19)--(4.18,.19);
\end{scope}
\end{tikzpicture}
\caption{Why protect both virtual arms? The entries are illustrative
times in layer order. The scored arm picks the first group throughout,
with $S=2$. Its match disappears when only the other arm changes.
Initially the folded winner opens at 5 and the loser at 8. The
ordinary value $S$ alone cannot keep those pairs in order.}
\label{pairs:twosides}
\end{figure}

\subsubsection*{A crossing at its own slope}
For an edge $(i,j)$ of length $d=j-i$ set $X=e^{-D}= (E_j/E_i)^{1/d}$.
The change of variables from the two exponentials to $X$ and
$Y=E_i+E_j$ gives
\begin{equation}\label{pairs:gamma}
 f_X(x)=\frac{d x^{d-1}}{(1+x^d)^2},\qquad
 (E_i,E_j)=\frac{Y}{1+x^d}(1,x^d),\qquad Y\sim\mathrm{Gamma}(2,1),
\end{equation}
with $Y$ independent of $X$. The density of $Y$ is $y e^{-y}$
for $y>0$. We use $0<x\le x_0$.

\subsubsection*{From the left}
Consider $i<0$ and $j\ge m-1$. For a virtual exterior witness,
a central gap crossed by the edge is clean at its opening $D$.
For an actual contact as in Lemma~\ref{pairs:touch}, suppose first
that $j$ is internal. Again a crossed gap is clean in the virtual
arm at $D$, and label $j$ there is the same. In either case
the three labels $l=m-4,m-3,m-2$ must all precede $j$. Hence
\[
       E_l\le x^{l-j} E_j = \frac{x^{l-i}Y}{1+x^d}.
\]
Conditional on $X,Y$ the three exponentials are independent of
the edge. Use $1-e^{-u}\le u$, $\E Y^3=24$ and
$\sum_l(l-i)\ge3m-6$ to bound the conditional probability given
$X=x$ by $24x^{3m-6}$. Integrating against \eqref{pairs:gamma} and
summing over $d=m+u+v$ gives an upper bound per arm of
\begin{equation}\label{pairs:left}
                  A(x_0)=24x_0^{4m-6}/(1-x_0)^2 .
\end{equation}
This covers virtual left witnesses even with both endpoints
exterior. For actual edges with both endpoints exterior the
internal comparison with label $j$ is unavailable. Charge these
separately by $x_0^{2m+2}/(1-x_0)^2$, from the minimum length.

\subsubsection*{Virtual right witnesses}
For $i\ge0,j>2m$ the crude bound \eqref{pairs:beta} suffices after
one saving. For the pair $(m+1,2m+1)$ replace $x_0^m$ by
$x_0^m/(1+x_0^m)$. At both floors in Theorem~\ref{pairs:short}
the saving $x_0^{2m}/(1+x_0^m)$ exceeds $A(x_0)$.
Thus one virtual arm is witnessed with probability at most
$\cB(x_0)$. For both comparisons we may use
\begin{equation}\label{pairs:eps}
              e=C(x_0)+2\cB(x_0),\qquad L=2e ,
\end{equation}
using the appropriate floor in each experiment. A virtual error
is included in an independent pair score. The cost of actual
contacts will enter as a single union bound.

\subsection{Right entries and the fold}\label{pairs-s5}\label{pairs:contact}

For the remaining actual entries write $i=m+1-v\ge0$,
$j=2m+1+u$, $u,v\ge0$, so $d=m+u+v$. At fixed $x$ the event
of a virtual gap being clean across this edge is decreasing in
the original exponential $E_i$ of the internal label, since
that label lies on the left side of the gap. The same holds
for unions and intersections of such events. Conditional on $X=x$,
the chance of any such decreasing event is at most $1+x^d$
times its ordinary chance at this slope. Indeed for each threshold $z$
\[
 \PP\{Y\le(1+x^d)z\}
 \le 1-e^{-(1+x^d)z}\le(1+x^d)(1-e^{-z}).
\]
The first inequality drops one exponential summand of $Y$.
Condition on the remaining virtual variables. The other actual
endpoint $j$ is absent from this virtual arm, so the assertion
follows. Against \eqref{pairs:gamma} we may therefore integrate the
ordinary chance simply against $d x^{d-1}\dd x$.

\subsubsection*{The five masses}
For $v=0,1,2$ the edge reaches the last $v+1$ of the four
central sites. A necessary condition is a clean gap in this set.
For $v\ge3$ all four sites are reached. If the scored arm is
hit, both central groups must have opened, at cost $C(x)$.
If the opposite arm is hit, it must have at least one open gap
while both groups are open on the scored arm. When $j$ is outside
the partner piece, its clock does not enter the partner extension.
Thus the latter cost is at most $R_4(x)C(x)$ after the preceding
density comparison. These estimates also upper bound the null
case, which uses only the scored arm.

If $j$ belongs to the partner piece we cannot use that product.
Add another cost of $R_4$ for this possibility. Such a contact
requires an edge from a physical left piece into its reflected
right piece. For a block with $a$ further used blocks closer to the
center, those two label intervals are separated by distance
at least $4+4a(m+1)$ from end to beginning. This follows by
subtracting the endpoints, using $n-1\ge4t(m+1)$. Thus
$u\ge3+4a(m+1)$, and for $v\ge3$ the length is at least
$m+6+4a(m+1)$. The partial spans never used a product.

Summing $x^d$ gives the following primitives and weights.
The first four rows are per arm. The last sums over all
$a\ge0$ and is used only once for the whole sample.
\begin{equation}\label{pairs:five}
\begin{array}{@{}lll@{}}
\toprule
\text{Right entry} & M_j(x) & w_j(x)\\
\midrule
v=0 & x^m/(1-x) & R_1\\
v=1 & x^{m+1}/(1-x) & R_2\\
v=2 & x^{m+2}/(1-x) & R_3\\
v\ge3 & x^{m+3}/(1-x)^2 & C(1+R_4)\\
\text{Extra at fold} &
 x^{m+6}/\big((1-x)^2(1-x^{4(m+1)})\big) & R_4\\
\bottomrule
\end{array}
\end{equation}
The primitives include arbitrarily distant endpoints, allowing
extra nonnegative terms. They account for individual actual
edges reaching other blocks without any assumption of independence
between errors.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.86cm,y=.81cm,font=\small]
\fill[deep!6,rounded corners] (1.6,-.38) rectangle (10.65,3.68);
\draw[deep,thick] (.3,0)--(14,0);
\foreach \x in {.55,1.98,3,4,5,6,7,8,9,10.27,11.88,13.28}
 \fill[deep] (\x,0) circle[radius=2pt];
\foreach \x/\t in {4.5/1,5.5/2,6.5/3,7.5/4}{
 \draw[pine,line width=1pt] (\x,-.23)--(\x,.3);
 \node[pine] at (\x,-.65){$\t$};}
\foreach \x/\n in {1.98/0,10.27/2m,11.88/2m+1}
 \node[deep] at (\x,-.65){$\n$};
\draw[deep!80,thick,-{Stealth}] (.55,.13)
 to[out=74,in=110] (5,.13);
\draw[rust,thick,-{Stealth}] (7,.13)
 to[out=57,in=120] (11.88,.13);
\draw[rust,thick,-{Stealth}] (4,.13)
 to[out=75,in=118] (13.28,.13);
\node[deep] at (2.65,2.31){Left entry};
\node[rust] at (9.13,1.96){One gap};
\node[rust] at (8.5,3.34){All four gaps};
\node[anchor=west,deep,font=\footnotesize] at (1.81,3.35){Retained labels};
\draw[thick,pine] (4.22,-.97)--(4.22,-1.14)--(7.78,-1.14)--(7.78,-.97);
\node[below,pine] at (6,-1.14){Four central gaps};
\end{tikzpicture}
\caption{A physical piece, with distances outside the center
compressed. The right entry starting just before gap 4 can only
matter if gap 4 is already open. A full span permits the stronger
two-group condition on the scored arm. The left entry has a fast
internal endpoint and a different estimate.}\label{pairs:edges}
\end{figure}

\subsubsection*{Summing the bound}
Put $\xi_i=i/256$ and take the floor ratio $x_0=\xi_J$. For each
row of \eqref{pairs:five} sum
\begin{equation}\label{pairs:integrate}
 K_j=\ind_{\{j\le4\}}M_j(\xi_{144})+
 \sum_{i=144}^{J-1} \overline w_j(\xi_i)
             \big(M_j(\xi_{i+1})-M_j(\xi_i)\big).
\end{equation}
Here the bar denotes an upper bound. On the initial interval
through $\xi_{144}$ we pay for all right entries, so no extra
charge at the fold is needed. On every other interval the weights
decrease with $x$, so the left endpoint suffices. The probability
of any contact needed in Lemma~\ref{pairs:touch} is at most
\begin{equation}\label{pairs:total}
  U_{\rm ext}=2t\left(A(x_0)+\frac{x_0^{2m+2}}{(1-x_0)^2}
                         +\sum_{j=1}^4 K_j\right)+K_5 .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{pairs:short}]
Use the following upper bounds at $m=44,t=66$, as verified in
Section~\ref{pairs:arithmetic}. The column headed by $e$ uses
\eqref{pairs:eps}. We deliberately round the last two costs up further
for the tail calculation.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Law & $J$ & $e$ & $U_{\rm ext}$ & $e$ used & exterior used\\
\midrule
$\Q$ &202&0.009291&0.00343768&0.0093&0.0035\\
$\Palt$ &204&0.008461&0.00479003&0.0085&0.0048\\
\bottomrule
\end{tabular}
\end{center}
Under $\Q$ condition on the fold. Lemmas~\ref{pairs:upper} and
\ref{pairs:touch} bound the rejection probability by the largest
upper tail at 77 plus 0.0035. The largest of the 67 tails is
at $j=0$ and is at most 0.04237938. Under $\Palt$ use
Lemma~\ref{pairs:lower} with $L=0.017$. The largest lower tail
at 76 is at $j=66$ and is at most 0.04471932. Add 0.0048
using Lemma~\ref{pairs:touch}.
\end{proof}

With 76 as the cutoff, the upper fair binomial tail for 132
trials is below 0.049. The balanced comparison in
Lemma~\ref{pairs:upper} already gives more than 0.0607 at this
cutoff. This rules out justifying 76 by this upper bound.
The actual conditional probability at 76 remains a separate
question.

\subsubsection*{What the sample sizes mean}
A \emph{protected} comparison counts a hit only when
the losing group has an earlier neighbor on each side
within the block, possibly at a distance.
The following are separate choices to make before seeing data.
Each label count is sufficient for conditional size at most
$5\%$ and average power at least $95\%$. We give no lower bound on
the number necessary.
\begin{center}
\begin{tabular}{@{}lrrrl@{}}
\toprule
Design & $m$ & first $t$ & labels & first cutoff\\
\midrule
Protected, fixed slope &206&144&119,233&159 of 288\\
Protected, opening slope &206&62&51,337&72 of 124\\
Shorter protected blocks &120&77&37,269&88 of 154\\
All hits, longer buffer &68&59&16,285&69 of 118\\
All hits, crossing bound &44&66&11,881&77 of 132\\
All hits, separated pairs &---&66&4,757&77 of 132\\
\bottomrule
\end{tabular}
\end{center}
For the last three rows keep $t$ fixed. In the protected rows use
all available blocks and recompute the critical count. The two
types of test have different calibrations.

\FloatBarrier
\section{Protecting the losing group}\label{sec-6}

Return to the protected count $H_{\rm p}$. Its rejection
threshold is exact for the balanced binomial comparison.
We still need to bound the probability of losing a hit under
shared clocks. We first impose an empty-flank condition at a
fixed slope and then integrate over the losing opening time.

\subsection{From a stationary calculation to actual power}\label{block-s9}\label{block:actual}

\subsubsection*{A bound on empty flanks}
Fix $x$ and hence the slope $s$. Write $r_j$ for the
probability that $j$ consecutive gaps on a stationary
arm contain no clean gap. In this subsection $r_j$ no longer
denotes a rate. With $G_j$ from \eqref{block:void} put
$F_j=\sum_{i=0}^{j-1}G_i$. Conditioning on the last
clean gap and then using \eqref{block:void} gives
\begin{equation}\label{block:voidbound}
 r_j=1-pF_j,\qquad
 G_j=r_j-\sum_{h=1}^j(u_h-p)G_{j-h}.
\end{equation}
Here $u_h$ is the $h$-factor truncation of $P_0$ in
\eqref{block:products}, by scaling the clocks of the $h$
labels against the first of the tail. In particular
$u_h\ge p$, so $G_j\le r_j$. Thus
$r_{j+1}=r_j-pG_j\ge(1-p)r_j$.

Use bounds $0<p_-\le p\le p_+<1$, set $z_0=1/(1-p_+)$
and take
\[
 W\ge\sum_{h\ge1}(u_h-p)z_0^h,\qquad
 W<1,\qquad 1-p_-(1-W)\le\gamma<1 .
\]
Then \eqref{block:voidbound} gives $G_j\ge(1-W)r_j$, hence
$r_j\le\gamma^j$. The chance that both central ordinary
groups on one arm contain a clean site is
\begin{equation}\label{block:both}
                1-2r_k+r_{2k}=p(2F_k-F_{2k}).
\end{equation}

For the numerical bounds use the endpoint method of
Section~\ref{block:integration} for $p_\pm$ and the first
twelve $u_h$. From $h=13$ on apply \eqref{block:omit} with
$J=h$ and $b=0$ to $u_h-p$, retaining $l\le12$ factors.
After multiplying the first bound at $h=13$ by $z_0^{13}$,
sum a geometric series of ratio $z_0x^{l+1}<1$. Use the
smallest of these upper bounds. The implementation only
uses $x$ with $z_0 x<1$. Round $\gamma$ up to a multiple
of $10^{-8}$.

\subsubsection*{Independent extensions}
Choose positive integers $r,g$ with
$k(m/2-1)=r+g$. Thus each arm piece includes the two
central groups and a flank of $r+g$ gaps on each side.
Use $r$ gaps of each flank nearest the center and reserve
the outer $g$ for protection against exterior inversions.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \l/\w/\name/\col in
 {0/1.45/{$g$}/deep,1.45/2.85/{$r$}/pine,4.3/1.3/{$k$}/rust,
  5.6/1.3/{$k$}/rust,6.9/2.85/{$r$}/pine,9.75/1.45/{$g$}/deep}{
 \fill[\col!10] (\l,0) rectangle ++(\w,.83);
 \draw[white,thick] (\l,0)--(\l,.83);
 \node[\col] at (\l+.5*\w,.42){\name};}
\foreach \x in {2.53,8.83}{
 \draw[thick,pine] (\x,-.09)--(\x,.91);
 \fill[pine] (\x,.94) circle[radius=.06];}
\draw[deep,thick] (0,-.13)--(0,-.29)--(11.2,-.29)--(11.2,-.13);
\node[below,deep] at (5.6,-.32){One arm piece with $mk+1$ labels};
\draw[rust,thick,-{Stealth}] (-.45,1.02)
 to[out=49,in=131] (1.55,1.02);
\node[anchor=west,rust] at (1.79,1.43) {An entering edge};
\node[anchor=west,pine] at (6.45,1.43) {Clean gap in each flank};
\end{tikzpicture}
\caption{The paired central comparison uses the two groups
of $k$ gaps. A clean gap on either side confines all later
inversions through the center to the piece. An inversion
entering the inner region from outside costs at least $g+2$
in label distance. The diagram is schematic.}\label{block:flanks}
\end{figure}

Under $\law$ keep the actual labels on every piece.
Complete each piece independently with new clocks on
both sides to make a bilateral physical arm. This
construction is only for the proof. Pair the arms in
their reflected orientations. These pairs are iid by
disjointness. For one such pair define $D$ as follows.
\begin{enumerate}
\item If any of the four inner flanks of length $r$
has no clean site at $s$, put $D=0$.
\item Otherwise start with $D_0$ and delete the credit
on each arm for which both central groups contain a
clean site at $s$.
\end{enumerate}
Thus $0\le D\le D_0$, and
\begin{equation}\label{block:loss}
                \E(D_0-D)\le
     L:=2p_+(2F_k-F_{2k})+8\gamma^r .
\end{equation}
In particular, writing $\bar a,\underline b$ for an
upper bound for $a_*$ and a lower bound for $b_*$ when
$k=2$, we have
\begin{equation}\label{block:mgf}
 \E z^{1-D}\le M(z):=
 1+(z-1)(\bar a+L)-(z-1/z)\underline b \qquad (z>1).
\end{equation}
Indeed one lost credit increases the integrand by at most
$z-1$. At $k=1$ set \emph{both} constants equal to the
same lower bound for $b_*$ because $a_*=b_*$ and the
combined coefficient is $1/z-1<0$.

\begin{lemma}[Exterior error]\label{block:external}
If $D_j$ are the scores from these independent extensions,
then for all $\delta>0$ and $t\ge1$,
\begin{equation}\label{block:externalerr}
 \law\left\{H_{\rm p}<\sum_{j=1}^tD_j-\delta t\right\}
       \le \frac{8x^{g+2}}{\delta(1-x)^2}.
\end{equation}
Here the probability includes the independent extensions.
\end{lemma}
\begin{proof}
On either actual arm piece exclude inversions at slope $s$
with an endpoint outside the piece which cross any gap in
the inner region of $2r+2k$ gaps. On this event every clean
site in the virtual inner region is also clean in the
actual sample, since internal pairs are unchanged.

Suppose all four virtual flanks succeed. Each central gap
then has the same time in the two experiments after replacing
every time below $s$ by $s$. In fact in both samples the
same two clean flanking gaps exclude all exterior inversions
at every slope at least $s$. This identity passes to group
minima and folded minima of maxima. Whenever a point
contributes to $D_j$, the ordinary loser's time is above
$s$. Its predicted comparison on the fold also has loser
above $s$, because at every layer of that group this arm's
gap is still dirty. Both comparisons are therefore preserved
with the same winners. Earlier groups on either side are
supplied by the clean flanks. Thus the actual test credits
the point. Requiring correctness of the order among two
values below $s$ would not follow from this argument.

For a pair at distance $d$ the inversion probability is
$x^d/(1+x^d)\le x^d$. Number a piece's labels from 0 to
$mk$. From the left the excluded pairs have first index
at most $-1$ and last at least $g+1$. Sum the two geometric
series to get $x^{g+2}/(1-x)^2$. There are two ends on
each of two arms, and at most two points to lose per bad
block. Take the expectation of the sum of these charges,
then apply Markov's inequality. No independence of the
bad blocks is needed.
\end{proof}

\subsubsection*{The threshold and two designs}
For $t$ paired comparisons write $b_t$ for the largest
integer surplus $H_{\rm p}-t$ that does not reject at level $1/20$.
This also defines $b_t$ when full success does not reject.
For all $t\ge T$ use
\[
 \frac{b_t}{t}\le u_T:=
  \max\left(\frac1{20},
       \max_{T\le j\le1200}\frac{b_j}{j}\right).
\]
Above 1200, a surplus of $t/20$ or more has fair tail at
most $e^{-t/400}<1/20$ by the bounded independent sum
inequality. Up to 1200 evaluate the binomial sums exactly.

Combining \eqref{block:mgf} and \eqref{block:externalerr} bounds
the miss probability by
\begin{equation}\label{block:power}
     \frac{8x^{g+2}}{\delta(1-x)^2}
              +\big[M(z)z^{\delta+u_T}\big]^t .
\end{equation}
Indeed, apart from the first error, a miss requires
$\sum_j(1-D_j)\ge-t(\delta+u_T)$. Apply exponential
Markov to the independent scores.

\begin{table}[ht]
\centering
\caption{Parameters and upward bounds for \eqref{block:power}.
Displayed decimals for $x$-dependent upper bounds are
rounded independently. Calculate $M(z)$ before rounding
its inputs for display.}\label{block:tab}
\begin{tabular}{@{}lrr@{}}
\toprule
 & Width 1 & Width 2\\
\midrule
$m$, $T$ & $198,\ 60$ & $206,\ 144$\\
$r$, $g$ & $64,\ 34$ & $152,\ 52$\\
$x$ & $171/256$ & $189/256$\\
$\delta$, $z$ & $0.006,\ 1.577$ & $0.003,\ 1.331$\\
$b_T$, $u_T$ & $9,\ 3/20$ & $14,\ 7/72$\\
\midrule
$p_+$ & 0.14851290 & 0.06515440\\
$\gamma$ & 0.90152290 & 0.95698103\\
$L$ & 0.10913185 & 0.06569542\\
$M(z)$ & 0.88413148 & 0.95132969\\
Exterior & 0.00594022 & 0.00298043\\
Independent scores at $T$ & 0.04392540 & 0.04696874\\
Total at $T$ & 0.04986561 & 0.04994916\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Conclusion of the proof of Theorem~\ref{block:dir}]
For width one take $\underline b=\bar a=2d(1-d)$
where $d=0.42510491$. For width two take
$\bar a=2(l_1+l_2)(1-l_1-l_2)$ and the lower expression
in \eqref{block:two} as specified after \eqref{block:bounds}.
Table~\ref{block:tab} gives sufficient designs. One can verify
the final inequalities even with $M(z)$ rounded up to
$0.884132$ and $0.951330$, respectively, and exterior
charges bounded by $0.005941$ and $0.002981$. At $t=T$
the exponents $T(\delta+u_T)$ are $234/25$ and $1804/125$.
Raising the positive comparison to the denominator gives
a rational check. In particular the bases in the second
term of \eqref{block:power} are below one. The bound holds for
all $t\ge T$, hence for all $n\ge2kT(m+1)+1$.
\end{proof}

\subsection{Keeping the protection check}\label{pairs-s6}\label{pairs:protected}

Here we retain the procedure of Section~\ref{block-s3}. In each physical
arm piece credit a correct comparison only if the losing group has
an earlier group somewhere on each side within that arm piece.
The winner already supplies one side. Read earlier according to
the original list order at ties. Equivalently the loser must
lie off both paths from the piece root to its two ends.
Call the protected hit count $H_{\rm p}$. With $t$ available
blocks, reject if $H_{\rm p}\ge h_t$, where
\begin{equation}\label{pairs:crit}
 h_t=\min\left\{h>t:\ 20\sum_{i=h}^{2t}\binom{2t}{i}\le4^t\right\}.
\end{equation}
One may always use $t=\lfloor q/(m+1)\rfloor$. The alternative
convention allows the last block when a single spare central
gap suffices. This means replacing $q$ in this floor by
$q+\ind_{\{n\ge4q+2\}}$. In either convention all $2t$ pieces
use disjoint sets of labels. Use the actual $t$ for the cutoff.

\begin{theorem}\label{pairs:protectedthm}
At each of the following prespecified spans the protected test has
conditional size at most $1/20$ and average power at least $19/20$
at all counts from $T$ onwards.
\begin{center}
\begin{tabular}{@{}rrrrl@{}}
\toprule
$m$ & $T$ & labels sufficient & $h_T$ & argument\\
\midrule
206&62&51,337&72&opening slope\\
120&77&37,269&88&opening slope\\
142&110&62,921&123&single floor\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

By the paired-direction argument of Section~\ref{block-s3}
the upper tail is largest at the balanced comparison. This gives
\eqref{pairs:crit} for either choice of $t$.

\subsubsection*{Paying only for the exposed side}
For power return to the virtual extensions. Write $m-2=r+g$.
On each side of the four central gaps keep a flank of the nearest
$r$ raw gaps and an outer buffer of $g$ gaps. Delete a virtual hit
if $S\le s_0$. For the remaining hits ask for a gap already open
at $S$ in the flank on the loser's outer side, the side away
from the winner. Delete the hit if none is present. On either
arm, write $L_\ell,L_r$ for upper bounds on the probabilities
of failure for a left or right exposed flank, with $S>s_0$.
Counting failures even on wrong predictions allows
\begin{equation}\label{pairs:loss}
                       L=2\big(C(x_0)+L_\ell+L_r\big).
\end{equation}
One choice for both bounds is $1-R_r(x_0)$ since the clean set
grows. This gives the single-floor row.

Call a block bad if, at the floor, any actual exterior inversion
reaches the center or the two inner flanks, or any virtual
exterior inversion reaches the center, on either arm. Its
probability is at most
\begin{equation}\label{pairs:charge}
              U_b=4(x_0^{g+2}+x_0^m)/(1-x_0)^2 .
\end{equation}
The two distances are the nearest possible from an exterior
label. Off this event the clipped central times agree. The
virtual flank gap open before $S$ is also open in the actual
arm before $S$, since the internal clocks agree and exterior
inversions at or above the floor are excluded there. This
supplies the second earlier group. Thus outside bad blocks
each retained hit receives credit. This argument only needs
one flank per hit. It uses no independence of the bad blocks.

\subsubsection*{The slope of the later opening}
To sharpen \eqref{pairs:loss}, let the losing half open at its true
slope $s$. Center a stationary arm at its opening gap and write
$M$ for the largest tilted time among labels through zero,
attained at $-d$. Set $\lambda=x/(1-x)$. Conditional on the gap
being clean and on the left, the first right index $J$ has mass
$(1-x)x^{j-1}$ and mean $\eta=1/(1-x)$ in a fresh right race.
For a pattern $F$ of clean and dirty gaps near the opening,
the probability per unit slope of this crossing with that
pattern is
\begin{equation}\label{pairs:flux}
                \E[\ind_{\{\text{gap clean}\}} F\lambda M(d+J)] .
\end{equation}
Here $F$ denotes the indicator. This is the crossing identity of
Section~\ref{block-s7}. For fixed endpoints $-d,j$ substitute
the slope and common time at equality in their joint density.
The Jacobian contributes $(d+j)M e^{(d-j)s}$. Relative to the
left maximum and right survival to time $M$ the remaining
factor is $x^j M(d+j)$. The first right label under survival
has probability $x^j/\lambda$, and after this arrival the
remaining order is fresh. This yields \eqref{pairs:flux}. In particular,
after fixing the left configuration the two right coefficients
are nonnegative multiples of probabilities and first-index
moments, respectively.

\paragraph{Left flank.}
In physical order call the central sites $1,2,3,4$.
If site 2 (inner) opens the losing half, the first clean gap on its
right is at distance 1 or 2. If site 1 (outer) opens that half,
site 2 is dirty and the first clean gap on the right is at
distance 2 or 3. In either case failure needs at least $r$
preceding dirty gaps. The right probabilities sum to
\[
 c=(1-G_1)+2(G_1-G_2)+(G_2-G_3).
\]
Since $J$ is at most the distance to the first clean gap, the
sum of the right moments is at most
\[
 d_0=(1-G_1)+4(G_1-G_2)+3(G_2-G_3).
\]
For a denominator use the rate of first opening among $r+1$
sites. Sum over its $r+1$ possible positions. Requiring $r$
preceding gaps dirty at every position only lowers this rate.
Translation then supplies the same left restrictions as in the
numerator. With $V_l=\E[J\ind_{\{\text{first }l\text{ dirty}\}}]$
in the fresh race, the sums of the right coefficients are
$F_{r+1}$ and $\sum_{l=0}^r V_l\ge2F_{r+1}-1$. Indeed $J=1$
makes the first gap clean. Thus the charge for this flank is
bounded by integrating
\begin{equation}\label{pairs:leftflux}
              \max\left(\frac{c}{F_{r+1}},
                         \frac{d_0}{2F_{r+1}-1}\right)\dd R_{r+1}
\end{equation}
over increasing slopes above the floor. This comparison does
not require reversing an opening order.

\paragraph{Right flank.}
At site 4 there is no requirement on the right before testing
the flank. At site 3 one already knows that site 4 is dirty.
Call the number of these required dirty gaps $h$, respectively
0 and 1. In each case the left conditions of a later opening
are the same before and after adding the flank constraint.
The two right coefficients in \eqref{pairs:flux} go from $G_h,V_h$
to $G_{h+r},V_{h+r}$. Thus charge at most
\begin{equation}\label{pairs:rightflux}
 \min\left(1,\max_{h\in\{0,1\}}
       \max\left(\frac{G_{r+h}}{G_h},\frac{V_{r+h}}{V_h}\right)\right)
                 \dd C .
\end{equation}
We can use the full $\dd C$ since the contributions of 3 and 4
are nonnegative parts of this measure. Here $G_1=x$ and
$V_1/\eta=x(2-x)$, since the first gap is clean precisely
when $J=1$. Omitting the denominators at site 3 can undercharge
the loss. For example at $x=1/2$ one has $G_2/G_1=2/3>G_1$.

For the numerators with $l\ge1$ we use
\begin{align}
 G_l&\le1-R_l,\nonumber\\
 V_l/\eta&\le (1-x)^2
       \sum_{j=1}^l j x^{j-1}(1-R_{l-j+1})
                   +x^l(1+l(1-x)).\label{pairs:tilt}
\end{align}
The first bound follows by appending the missing left clocks,
which can only destroy clean gaps. For the second condition on
$J=j\le l$. The remaining order is a fresh race excluding $j$.
Reinsert $j$ with a fresh clock. Every clean gap at positions
$j$ through $l$ in this new race is also clean when $j$ is forced
first, since moving $j$ forward stays within the prefix at each
such gap. Bound that vacancy by the stationary one as before.
The last term is the exact normalized geometric tail moment
for $j>l$.

\subsubsection*{Numerical inputs}
For \eqref{pairs:leftflux} and \eqref{pairs:rightflux} partition $x$ into
steps of $1/256$ from $144/256$ to $x_0=J_0/256$. Bound each
coefficient by interval endpoints and multiply by an upper
increment of the relevant distribution in increasing $s$.
Beyond the larger slope, failure on a specified flank costs at
most $1-R_r(144/256)$. The following upper values use
\eqref{pairs:tilt}, including both denominators for the inner site.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$J_0$ & $r$ & $g$ & $C$ & $L_\ell$ & $L_r$\\
\midrule
204 &138&66&0.00623845&0.00133651&0.00065377\\
198 &64&54&0.01235217&0.00447427&0.00283733\\
\bottomrule
\end{tabular}
\end{center}
For the single floor take $J_0=186$, $r=97$ and $g=43$.
Section~\ref{pairs:arithmetic} describes the rounding rules.

\begin{proof}[Completion of Theorem~\ref{pairs:protectedthm}]
For $T\le t\le240$ use Lemma~\ref{pairs:lower} at $h_t-1$, adding $tU_b$
for the union of the bad blocks. The tables below use the displayed
roundings for $L,U_b$. They include every $t$ and every count
of the two endpoint factors.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$m$ & $L$ & $10^9 U_b$ upper & products & worst $t$ & miss upper\\
\midrule
206&0.019&19,102&27,208&62&0.04707961\\
120&0.045&44,005&26,158&77&0.04994597\\
142&0.082&30,594&23,056&110&0.04855607\\
\bottomrule
\end{tabular}
\end{center}

For $t>240$, $h_t-1-t\le 2t/25$. This follows from the
integer fair tails through 1200, then from the upper bound
$\exp(-t/400)$ at excess $t/20$ by Hoeffding's inequality.
Each bad block costs at most two points. Markov's inequality
bounds the chance of losing more than $t/50$ points that way
by $100U_b$. For an independent virtual score $D$ after deletions
and $z=13/10$,
\[
 \E z^{1-D}\le M=1+(z-1)(a+L)-(z-1/z)b.
\]
Indeed the expression before deletions is exact with $a_*,b_*$
and zero allowance. Each point deleted costs at most $z-1$.
A miss outside the exceptional event requires
$\sum(1-D)\ge-t/10$. Since $M^{10}z<1$ for each row, an upper
bound on misses is
\[
                    100U_b+(M^{10}z)^{24}.
\]
It is at most $0.00208952,0.00570428,0.02439749$, respectively.
This proves the all-larger-samples assertion.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.442cm,y=.82cm,font=\small]
\begin{scope}[shift={(-75,-2)}]
\foreach \i in {2,3,4,5,6}{
  \draw[deep!16] (75,\i)--(101,\i);
  \node[left,deep] at (74.9,\i){$\i\%$};}
\draw[deep] (75,6.16)--(75,1.8)--(101.24,1.8);
\foreach \i in {75,77,82,86,90,94,98,101}{
 \draw[deep] (\i,1.80)--(\i,1.67);
 \node[below,deep] at (\i,1.67){$\i$};}
\draw[dashed,rust,thick] (75,5)--(101,5);
\draw[pine,thick] plot[mark=*,mark size=1.4pt] coordinates {
(75,5.675639) (76,5.323695) (77,4.994597) (78,4.686977)
(79,4.399539) (80,4.131054) (81,3.880360) (82,4.989039)
(83,4.689265) (84,4.408692) (85,4.146190) (86,3.900685)
(87,3.671158) (88,3.456647) (89,3.256241) (90,3.069077)
(91,2.894343) (92,2.731269) (93,2.579132) (94,2.437247)
(95,2.304972) (96,2.181700) (97,2.066862) (98,2.611375)
(99,2.471139) (100,2.340221) (101,2.218047)
};
\foreach \x/\y in {82/4.989039,98/2.611375}{
 \draw[rust,thick] (\x,\y) circle[radius=2.9pt];}
\draw[rust,-{Stealth}] (85,5.62)--(82.27,5.12);
\node[anchor=west,rust] at (85,5.62){$92$ to $94$ hits};
\draw[rust,-{Stealth}] (97.4,3.59)--(97.94,2.78);
\node[anchor=east,rust] at (97.72,3.84){$109$ to $111$};
\node[anchor=west] at (75,6.53){\panel{Upper bound on misses}};
\node[deep] at (88,.59){Number of blocks $t$};
\end{scope}
\end{tikzpicture}
\caption{Protected decisions at $m=120$. Each dot is the largest
comparison tail plus the exterior charge, rounded up. Moving from
81 to 82 blocks raises the critical count by two. The bound jumps
back to almost five percent. These are deterministic upper bounds,
not observed frequencies.}
\label{pairs:steps}
\end{figure}

\subsection{Rational bounds for the tails and crossings}\label{pairs-s7}\label{pairs:arithmetic}

\subsubsection*{The short rule alone}
The calculation for Theorem~\ref{pairs:short}
uses rational arithmetic and the eight lower bounds in
\eqref{block:bounds}. For $R_1,\ldots,R_4$ only $u_1,u_2,u_3$
and an upper bound on $p$ are needed. Expand \eqref{pairs:product}
as the sum over all subsets $A$ of $\{1,\ldots,h\}$ of
\[
          \frac{(-1)^{|A|}}{1+\sum_{j\in A}(1-x)x^{-j}}.
\]
For $p$ use $u_{12}$ with each signed term rounded up to a
multiple of $10^{-18}$. For $C$, combine $2F_2-F_4$ before
multiplying by this upper endpoint. All remaining expressions
in \eqref{pairs:integrate} are rational. Both left-witness
charges in \eqref{pairs:left} are below $10^{-12}$, and even the smaller
saving at the virtual right end exceeds $8\cdot10^{-10}$.
For the tails multiply integer polynomials and divide by the
product of their masses. For instance the two lower comparisons
for $m=44$, in millionths, are exactly
\[
          (90027,523999,385974),\qquad
          (107027,489999,402974).
\]
Each upper comparison sums two independent Bernoulli trials
with chances $10093/20000$ each, or with chances $1,93/10000$.

\subsubsection*{Longer vacant intervals}
Here we also need lower bounds on $p$. Use the same signed
expansion with outward rounding on a $2^{-80}$ grid. To bound
$u_h-p$ for $h\ge12$, keep the first $l\le12$ product factors
bounded by their linear terms, drop $e^{-z}$ and sum over the
first omitted failures. Integrating gives the bound
\begin{equation}\label{pairs:omitted}
 \min_{0\le l\le12}
 \frac{l!\,x^{(h+1)(l+1)-l(l+1)/2}}
 {(1-x)(1-x^{l+1})}.
\end{equation}
At $h=12$ and $x>3/4$ also bound the failures for factors
13 through 19 separately, retaining $e^{-z}$ and six initial
factors in the signed expansion. Add \eqref{pairs:omitted} at $h=19$
and use the smaller valid bound as in Section~\ref{block-s8}.

To control the effect of rounding the $u_h$, set
$G(z)=\sum_{l\ge0}G_l z^l$ and $U(z)=\sum_{h\ge0}u_h z^h$.
Then
\[
 G(z)=\frac{1}{(1-z)U(z)},\qquad
 \frac{\partial}{\partial u_h}\frac{G(z)}{1-z}
                   =-z^h G(z)^2\qquad (h\ge1).
\]
For every decreasing nonnegative comparison sequence starting at
one, $G(z)$ has nonnegative coefficients since
$G_l=\sum_{h=1}^l(u_{h-1}-u_h)G_{l-h}$. Interpolate linearly
between decreasing sequences. It follows that $F_l$ is decreasing
in the componentwise order on these sequences.

Bound the first twelve $u_h$ outwards and
continue the upper sequence constantly at its last value, the
lower sequence at a lower bound on $p$. Iterate the positive
recursion with directed rounding to multiples of $10^{-10}$.
For the single-floor bound sharpen the upper
sequence through 32 with \eqref{pairs:omitted} and take successive
minima before the constant continuation. To apply
\eqref{pairs:leftflux}, use the smaller $x$ for lower bounds on $F_l$
and on subtracted $G_i$, the larger for added $G_i$. In
\eqref{pairs:tilt} bound the nonnegative factors separately by their
endpoint maxima. For $h=1$ the normalizing denominators in
\eqref{pairs:rightflux} take their lower endpoints. Round each panel
cost up. All the charges in Figure~\ref{pairs:steps} are upper
bounds. The jumps occur when the binomial cutoff changes.

\FloatBarrier
\section{Recovering the full rate at fixed width}\label{sec-7}

A short score sacrifices most of the comparisons revealed
by a tree. We now allow blocks of many lengths, retain all
their internal comparisons, and learn the distribution of
the observed pairs. The cost of the two boundary paths
will be negligible per group. The price of learning a
table of tree probabilities can still be large at finite
sample sizes.

\subsection{Paying for the missing order}\label{block-s4}\label{block:empirical}

\subsubsection*{One length}
We now use every comparison available inside each block.
The entry $X$ below is always a tree or a pair of trees.
Take $Y$ from the fixed side of Theorem~\ref{block:inf}.
A rank on a block compares just the entries of that
block, pooling both pieces for the ordinary rank. When
times are available use their ranks.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Data & $X$ & $Y$ & Alphabet size $D$ for $X$\\
\midrule
$T,U$ & two arm trees & folded tree & $\cats_m^2$\\
$T,S$ or $T,C$ & two arm trees & folded rank & $\cats_m^2$\\
$R,U$ or $A,U$ & folded tree & ordinary rank & $\cats_m$\\
\bottomrule
\end{tabular}
\end{center}
Here $\cats_m=\binom{2m}m/(m+1)$. Take $M$ from the
$X$ side, with both ordinary messages when appropriate.
Use hats for entropy and mutual information under the
empirical law of the $t$ triples $(X,Y,M)$. This means
sampling one of the $t$ positions uniformly with the data
held fixed. Write $n_y$ for the frequency count of $y$.
Define
\begin{equation}\label{block:ev}
 \evid_m=
 \frac{\exp\{t[\II(X;Y)-\HH(M)]\}}
 {\displaystyle\prod_{y:n_y>0}
                 \binom{n_y+D-1}{D-1}} .
\end{equation}
Use one when there are no blocks. The product just
counts how many tables of latent letters can be formed
with the prescribed row totals.

\begin{lemma}\label{block:table}
Under $\Q$, $\evid_m$ has conditional mean at most one
given the fixed side.
\end{lemma}
\begin{proof}
Let $X^\circ$ be the latent version of $X$. By
Lemma~\ref{block:keep}, the empirical variables satisfy
\[
 \II(X;Y)\le\II(X^\circ,M;Y)
       \le \II(X^\circ;Y)+\HH(M).
\]
No independence was used. Under the conditional null law,
the $X^\circ$ are iid with some distribution $\pi$ on
$D$ letters. A table with row distributions $p_y$ has
probability at most
\[
 \exp\bigg\{-\sum_y n_y\KL(p_y\Vert\pi)\bigg\}
             \le \exp\{-t\,\II(X^\circ;Y)\}.
\]
For the first inequality replace $\pi$ in each row by
$p_y$, then use the probability bound one. For the second
subtract the divergence of the overall empirical distribution
from $\pi$, multiplied by $t$. Multiplying by the numerator
upper bound and summing the tables proves the claim.
\end{proof}

Both charges have a role. In an abstract binary example
with two distinct target letters and two iid latent
Bernoulli$(1/3)$ letters, $X=X^\circ$ and constant $M$,
the mean of the numerator alone is $7/3$. Conversely,
give 16 balanced binary targets and force $X=Y$ by
sending $M=X$, ignoring $X^\circ$. Dropping the message
charge but retaining the table divisor gives the constant
$2^{16}/81$.

\subsubsection*{One statistic}
Without choosing a length from the observations, set
\begin{equation}\label{block:mix}
                 \evid=\sum_{j\ge1}2^{-j}\evid_{2^j}.
\end{equation}
The sum is finite to compute. At the first unused length
$m$ add $2/m$ for the remaining terms. This also bounds
$\evid$ away from zero by $1/(q+1)$. Lemma~\ref{block:table}
gives the claimed finite property by taking a weighted
average. Tests with different fixed sides cannot in
general be mixed while retaining the same conditional
assertion.

Only integer counts enter. Put $F(V)=\prod_v n_v^{n_v}$
over nonempty cells of an empirical variable $V$.
The numerator of \eqref{block:ev} is exactly
\[
                      \frac{F(X,Y)F(M)}{F(X)F(Y)}.
\]
The implementation uses integer arithmetic and rational
division. An alternating example at $k=2$ uses 4096
blocks of four, with the first and last positions
earliest and the two interior positions trading places
on both records. The messages are constant and both
records identify the alternating bit. On two trees
\[
              \evid_4=2^{4096}/\binom{2048+195}{195}^2
                         >10^{660}.
\]
The table divisor can more than cancel all the observed
information at smaller counts.

\subsubsection*{Work}
With index arithmetic, comparisons and real arithmetic
charged one operation each, \eqref{block:mix} can be evaluated
in $O(q\log^2(2q))$ work and $O(q)$ active words. At one
length restrict compatible priorities and form local
trees by a stack. Sort the ranks within each piece or
pair as required. Index tree arrays, permutations and
mark strings by a trie with balanced search among the
children. There are $O(q)$ symbols to insert in total
at that length, with $O(\log(2q))$ comparisons per symbol.
The Catalan number costs $O(m)$ arithmetic operations and
the binomial product costs $O(t)$ by using the lower
indices $n_y$ in the equivalent binomial coefficients.
Powers cost at most as many multiplications as their
exponents. Sum over the dyadic lengths. The supplied
implementation uses dictionaries and library operations
on large integers. The work bound does not assert the same
complexity in bits. The two small tests use only linear
indexed work, including summing a tail by successive ratios.

\subsection{Concentration and the optimal exponent}\label{block-s5}\label{block:rates}

\subsubsection*{Inputs and limits}
We use three facts about the experiment. We specify them
since independence of the recomputed blocks alone does not
give a power theorem.
\begin{enumerate}
\item For each of the observations in Theorem~\ref{block:inf},
the actual information density
$\imath_q=\log(\dd\law/\dd\Q)$ satisfies
$\imath_q/q\to f$ in $L^1(\law)$. In the stationary
experiment, with $X_m,Y_m$ as in the table for $m$
successive groups,
\begin{equation}\label{block:ratesid}
               m^{-1}\mi(X_m;Y_m)\longrightarrow f>0.
\end{equation}
These are the fixed-width identifications of
\cite{grouping}. At width one $l_1$ denotes the
folded tree entropy rate. Splitting the ordinary tree
into two trees in \eqref{block:ratesid} does not require
discarding comparisons between the arms in the pooled
rank.
\item At each fixed length and stride, empirical averages
of bounded functions of a block deviate by a fixed
positive amount from their stationary means with
probability exponentially small in $q$ under $\law$.
This is the local comparison lemma of
\cite[Section~5.1]{grouping}. Its proof uses the raw finite
line estimate of \cite[Section~3.1]{grouping} before grouping,
so includes width one. In brief, for a fixed truncation
radius the block neighborhoods split into a bounded
number of independent classes after omitting ends and
seam. The raw estimate ensures that, except with
exponentially small probability, the proportion of
gaps with nonpositive slopes or with excessively long
maximizing edges is arbitrarily small when the radius
is sufficiently large. This permits the fixed-radius
comparison even at exponentially small error probabilities.
\item Each stationary row in a block of length $m$ has
expected number of marked sites $O_k(\log^3(2m))$.
For either end this is the spine estimate of
\cite[Section~7.5]{grouping}. One can see the order by
comparing a possible record at distance $b$ to a
subset of order $b/\log^2(2b)$ independent restricted
competitors, including itself. At a single raw gap
the restriction to $h$ labels on either side fails
with probability at most
\begin{equation}\label{block:local}
                   C\exp(-c\sqrt h)
\end{equation}
on either a finite or infinite line with room for
the restriction. Use $\lfloor\sqrt h\rfloor$
independent crossing pairs of lengths at most $2\sqrt h$
at slope $1/\sqrt h$. If none wins its chance is
exponentially small in $\sqrt h$. Above that slope
sum $\ell e^{-\ell/\sqrt h}$ over omitted lengths
$\ell\ge h$. Taking $h$ a sufficiently large multiple
of $\log^2(2b)$ makes errors negligible. Sum the record
probabilities over $b$. Reversing the scan proves the
other end.
\end{enumerate}

Let $M_m$ denote the stationary message. Encoding its set
by membership bits and the root by one index per row gives
\[
 \ent(M_m)=O_k(\log^4(2m)).
\]
Indeed for a set of expected size $s$ on $m$ positions the
sum of individual entropies is at most $m$ times the
binary entropy at $s/m$, by concavity.

\begin{proof}[Proof of Theorem~\ref{block:inf}]
At fixed $m$ the empirical law of $(X,Y,M)$ converges to
the stationary block law with exponentially small
probability of any fixed deviation, by the second input
and a finite union bound. The table divisor has logarithm
at most $|\mathcal Y_m|D\log(t+1)$, where
$\mathcal Y_m$ is the alphabet of $Y$. Entropy is
continuous on fixed finite alphabets. Thus, with
exponential control of each fixed deviation,
\begin{equation}\label{block:bm}
 q^{-1}\log\evid_m\longrightarrow
 B_m=\frac{\mi(X_m;Y_m)-\ent(M_m)}{m+1}.
\end{equation}
Here the denominator charges the missing group.
By \eqref{block:ratesid} and the spine bound, $B_m\to f$.
Choose a sufficiently large \emph{fixed} dyadic length.
Its constant weight gives the asserted exponential lower
tail for \eqref{block:mix}.

For the other direction, $\E_\law[\evid\exp(-\imath_q)]
\le1$. Thus the positive part of $\log\evid-\imath_q$
has expectation at most one. The first input gives
convergence of the normalized upper excess in mean.
The lower deficit is bounded by $f+\log(q+1)/q$ and
tends to zero in probability. This proves the $L^1$
claim.

Reject at $\log\evid\ge q(f-\eta)$. The false-positive
probability is at most $e^{-q(f-\eta)}$ even conditionally,
and the miss bound eventually beats every specified
subexponential tolerance. Let $\eta$ decrease along a
sufficiently slow sequence. Conversely the part of any
test's power coming from $\imath_q>q(f+\eta)$ goes to
zero. Its remaining power is at most $e^{q(f+\eta)}$
times its size. This proves optimality to first order
and also gives $B_m\le f$ at every fixed length.
\end{proof}

\subsubsection*{How slowly may the block alphabet grow?}
Here is a quantitative one-sided bound. It measures a
possible shortfall from the limiting rate, without
requiring a finite-length bound on the true likelihood.

\begin{proposition}\label{block:speed}
At fixed width, as $q\to\infty$, with $u=\log\log q$,
\[
 \E_\law\left(f-\frac{\log\evid}{q}\right)_+
 \ =\
 \begin{cases}
  O_k(u^6/\log q)&\text{two trees},\\
  O_k(u^{9/2}/\sqrt{\log q})&\text{one tree and one rank or time list}.
 \end{cases}
\]
\end{proposition}

\begin{proof}
First,
\begin{equation}\label{block:blockloss}
 0\le f-B_m\le
 \begin{cases}
 O_k(\log^6(2m)/m)&\text{two trees},\\
 O_k(\log^4(2m)/\sqrt m)&\text{the other cases}.
 \end{cases}
\end{equation}
For two trees this follows from the block bounds in
\cite[Section~7.5]{grouping}, adding message and guard costs.
For a rank here are details of the histogram argument.
Take $b=\lceil\sqrt m\log^2(2m)\rceil$ and $a=\lfloor
m/b\rfloor$ for large $m$. Drop the last $m-ab$ groups.
In each block of $b$ use the opposite tree and the times
of the ranked side binned by $\lfloor b\,\cdot\rfloor$.
Their mutual information is at least
$bf-O_k(\log^6(2b))$, and dependence between $a$ such
blocks costs at most $O_k(a\log^6(2b))$, by the marked
entropy and total correlation bounds there. The tree on
the whole stretch determines all these block trees.
Cap the bins at $\lceil10b\log(2b)\rceil$, losing
$O_k(b^{-8})$ entropy per time by the exponential tail
of the slope. The ranks on the stretch and a \emph{single}
histogram determine the capped bins. Charge
$O(b\log(2b)\log(2m))$ for this histogram, valid also
for pooled ranks. Add $O_k(b)$ for the discarded length
in the benchmark, the message charge and one guard.
Dividing by $m+1$ proves \eqref{block:blockloss}.

Only to bound the sum, choose the largest dyadic $m$ below
\[
 \frac{\log q}{128}\quad\text{for two trees},
 \qquad
 \frac{\log q}{128\log\log q}\quad\text{for one rank}.
\]
For large $q$ the alphabet size $N$ of the triple, and
also $|\mathcal Y_m|D$, are at most $q^{1/8}$. Indeed
each tree has at most $4^m$ values, each rank at most
$(2m)!$, and the message is a function of $X$.

Use radius $h=\lceil C_0\log^2 q\rceil$ in \eqref{block:local}
with a sufficiently large constant. Replace the repeated
blocks by their truncated versions away from the ends
and seam. Each replacement costs $O_k(mq^{-4})$ in
probability and the same error compares its distribution
with the stationary one. At most $O_k(h+1)$ blocks are
discarded. The truncated block indicators are independent
beyond $O_k(h+1)$ strides. The sum over letters of the
variances of their empirical frequencies is
$O_k((h+1)/t)$ because only neighboring indices matter
in the double sum and the absolute covariances of the
matching letter indicators sum to at most two. Cauchy--Schwarz gives mean total variation
error at most
\[
 O_k\left(\sqrt{N(h+1)/t}+(h+1)/t+mq^{-4}\right).
\]
This is polynomially small. For mean variation $\delta$
the mean entropy error on an alphabet of size $N$ is at
most the binary entropy at $\delta$ plus $\delta\log N$,
by coupling and concavity. Hence all empirical errors,
the table charge divided by $q$, rounding the block count,
and the mixture weight cost per group are negligible
compared with \eqref{block:blockloss}. Substitute the chosen
lengths there.
\end{proof}

\section*{Further questions}\label{sec-end}
How many labels does one actually need for $5\%$ conditional
size and $95\%$ average power? At width two our shortest
guarantee uses just two predictions from each block. The
whole-block test uses more comparisons but pays to learn
their joint law. A lower bound for the pair of trees
would make the potential gain from overlapping comparisons
more precise.

At larger fixed widths, can one combine a useful finite
power bound with the optimal rate? For growing widths
the rotation test of \cite{timing} uses a different
source of local variation. It remains to quantify the
power available from short records in that regime.

\par\medskip\noindent\textbf{A note on process.}\enspace
Learned Response Labs is a research collaboration between the author
and AI systems. The author directed this work. OpenAI ChatGPT contributed
ideas about permanent cuts. OpenAI Codex developed the arguments,
drafted this article and wrote the computational checks. A separate
Codex session checked the article against its source material. These
reviews used the same model family. The results are proof candidates
pending external mathematical review.\par

\end{document}